\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

 \newtheorem{remark}[theorem]{Remark}

\title{Perfect t-embeddings: existence}

\begin{document}

\begin{abstract}

  This note gives an affirmative answer to an open question posed 
  in~\cite{CLR2}.  Namely, it demonstrates the existence of perfect t-embeddings 
  for each sufficiently non-degenerate planar bipartite graph $G$ with positive 
  edge weights. The non-degeneracy condition on $G$ is formulated in terms of 
  its perfect and almost perfect matchings, see~\eqref{main:matching}
  and~\eqref{main:corner}, and does not concern the choice of edge weights.

  The proof and the main part of the writing were produced by GPT-6 Astra in 
  response to a series of prompts. We manually added Section~\ref{subsec:The 
  description of the problem} to put this result into a bigger context and 
  slightly edited the introduction in order to improve the readability. We plan 
  to provide a better human-digested version of this result later.

\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:introduction}

\subsection{The description of the problem}
\label{subsec:The description of the problem}

T-embeddings are geometric embeddings associated with planar bipartite graphs 
equipped with the dimer model, that is, with positive edge weights determining 
the dimer partition function. Introduced in~\cite{CLR1} and~\cite{KLRR}, these 
embeddings encode properties of the dimer model in their geometry. Every 
sufficiently non-degenerate dimer graph admits a continuous family of 
t-embeddings of its augmented dual~\cite{galashin2024amplituhedra-I, BLR} that 
are parametrized by suitably defined boundary conditions. A natural question is 
whether such boundary conditions can be chosen `canonically'.

A possible answer to this question was proposed in the preprint~\cite{CLR2} 
where `perfect' boundary conditions were introduced. These boundary conditions 
ultimately allow one to link the behavior of the dimer model on large graphs 
with the Lorentzian geometry of the corresponding t-surfaces, the latter being 
natural lifts of t-embeddings to the Minkowski space~$\mathbb{R}^{2,2}$.
Variants of this link for s-embeddings of the planar Ising model and Tutte's 
embeddings of resistor networks have been discussed 
in~\cite[Section~2.7]{Chelkak2024SEmbeddings} and~\cite{BCLR}, respectively.

The relevance of `perfect' boundary conditions for several particular cases was 
demonstrated in a series of works~\cite{ChR, BNR1, BNR2, BNR3, 
keating2025perfect}, mostly for graphs with the outer face of degree~$4$, for 
which the existence result is known.  However, it remained unclear whether 
perfect t-embeddings exist for general dimer graphs with higher degree of the 
outer face, which put some doubt on the general framework advocated 
in~\cite{CLR2}. This manuscript resolves the existence question in the 
affirmative: it is proved that perfect t-embeddings exist, though are not 
unique, for every sufficiently non-degenerate planar bipartite graph equipped 
with arbitrary positive edge weights. The non-degeneracy assumptions are 
formulated in terms of almost perfect matchings and have the same spirit as the 
ones introduced in~\cite[Section~4]{kenyon2004dimers} and the later 
works~\cite{galashin2024amplituhedra-I} and~\cite{BLR}.

\subsection{T-embeddings and perfectness} \label{geo:definitions} 

Let $G$ be a finite planar bipartite graph with positive edge weights.  Its
white and black vertex sets are denoted by $\mathsf W$ and $\mathsf B$.  We
distinguish a simple outer boundary cycle.  The \emph{augmented dual} $G^*$ is
obtained from the usual planar dual by replacing its outer dual vertex by a
cycle: each incidence with the old outer vertex is retained at a separate vertex
of this cycle, in its cyclic order. Thus the new boundary vertices of $G^*$ have
degree three.  Equivalently, attach one new leaf of the opposite color to each
vertex of the outer cycle, put these leaves on the boundary of a disk, and take
the disk dual.  We denote this leaf-augmented bipartite graph by $\Gamma$.

Following~\cite{CLR1, KLRR} we define a \emph{t-embedding} to be a planar 
realization
$\mathcal T$ of $G^*$ whose edges are straight segments, whose bounded faces are
convex polygons, and whose black face angles at each interior dual vertex sum to
$\pi$.  The white face angles then also sum to $\pi$. The edge lengths must be
gauge equivalent to the prescribed weights: there are positive functions
$g^\circ,g^\bullet$ such that \[ |\mathcal T(v')-\mathcal T(v)|
=g^\circ(w)\chi_{wb}g^\bullet(b) \] for every dual edge $vv'=(wb)^*$. Let us
emphasize that the faces of $\mathcal{T}$ are assumed to have non-empty interior unless
they correspond to degree-two interior primal vertices; in the latter case these
faces must correspond to nonzero segments.

A convenient way to approach the construction of t-embeddings goes via the
notion of Coulomb gauges introduced in~\cite{KLRR}.  Let $K$ be a real Kasteleyn
matrix, with rows indexed by $\mathsf W$ and columns by $\mathsf B$.  Its edge
entries are $K_e=\pm\chi_e$, with the signs around a bounded face of length $2m$
having product $(-1)^{m-1}$. The matrix entry $K(w,b)$ is the sum over edges
joining $w$ and $b$; for a simple graph it is just $K_{wb}$. This signing makes
all perfect-matching terms in $\det K$ have the same sign. A pair of complex
functions $\mathcal F^\circ$ on $\mathsf W$ and $\mathcal F^\bullet$ on $\mathsf
B$ is a \emph{Coulomb gauge} if
\[
  \sum_bK(w,b)\mathcal F^\bullet(b)=0\quad(w\notin\partial G), \qquad
  \sum_wK(w,b)\mathcal F^\circ(w)=0\quad(b\notin\partial G).
\]
Orient each original dual edge $e^\ast = (wb)^\ast$ with its black primal 
endpoint on the right and define (to agree with the boundary increments in 
\eqref{red:boundary-increments}, we use the following common overall minus sign 
in the edge forms):
\begin{equation}
  \label{geo:forms}
  d\mathcal T(e^*)=-\mathcal F^\bullet(b)K_e\mathcal F^\circ(w), \qquad 
  d\mathcal O(e^*)=-\mathcal F^\bullet(b)K_e \overline{\mathcal F^\circ(w)}.
\end{equation}
The two forms are closed and therefore have primitives, defined up to 
translations. The convention in~\cite[Equation~(4.2)]{CLR2} omits both minus 
signs; the two conventions differ
by a rotation by $\pi$ in each complex plane. Note that arbitrary Coulomb gauges 
give only a \emph{t-realization}: the faces of $\mathcal{T}(G^\ast)$ can be degenerate,
have self-overlaps and wrong orientation. 

If $\mathcal{T}$ is a genuine t-embedding, we call the primitive $\mathcal O$ is its
\emph{origami map}. On a white face it is an orientation-preserving
Euclidean isometry, and on a black face it is an orientation-reversing
Euclidean isometry. Indeed, where the corresponding gauge is nonzero,
\[
 d\mathcal O
  =\frac{\overline{\mathcal F^\circ(w)}}{\mathcal F^\circ(w)}
       d\mathcal T\quad\hbox{on a white face},
 \qquad
 d\mathcal O
  =\frac{\mathcal F^\bullet(b)}{\overline{\mathcal F^\bullet(b)}}
       d\overline{\mathcal T}\quad\hbox{on a black face}.
\]
The map $(\mathcal T,\mathcal O)$ can be view as a piecewise-linear surface in
$\mathbb{R}^{2,2}\cong \mathbb C^{1,1}=\mathbb C^2$ called the \emph{origami lift}. If
we equip $\mathbb{C}^{1,1}$ with the real quadratic form
\[
 q(z,w)=|z|^2-|w|^2,
\]
then every face of this surface will be contained in a totally null affine 
plane. The group $O(2,2)$ of Lorentz isometries act naturally on these lifted
surfaces; their action on the Coulomb factors
is real linear. In particular, such an isometry send t-embedding to another 
t-embedding as soon as it belongs to the connected component of the identity in 
$O(2,2)$ and keeps the boundary of $\mathcal{T}$ to be non self-intersecting.

As originally defined in \cite[Definition~2.2]{CLR2}, a \emph{perfect 
t-embedding} is a t-embedding whose boundary polygon is tangential to the unit 
circle, and every
nonboundary edge incident to a boundary vertex lies on the interior
angle bisector there. The boundary polygon need not be convex.
After the origami map has been rotated and translated appropriately,
this condition has the more invariant Lorentz description
\begin{equation}\label{geo:hyperboloid}
  |\mathcal T(v)|^2-|\mathcal O(v)|^2=1,
  \qquad \operatorname{Im}\mathcal O(v)=0
  \qquad(v\in\partial G^*).
\end{equation}
Writing $\mathcal W=\mathcal O+\mathrm i$ gives exactly
\begin{equation}\label{geo:null-slice}
  |\mathcal T(v)|^2-|\mathcal W(v)|^2=0,
  \qquad \operatorname{Im}\mathcal W(v)=1.
\end{equation}
Note that these algebraic conditions in fact guarantee the properness of the 
embedding of one additionally assumes that the boundary has the winding 1 around 
the origin, the bisector edges are pointing inwards and the polygonal faces of 
$\mathcal{T}$ have non-empty interior, see~\cite[Theorem~4.1]{CLR2}. The first two
conditions boil down to concrete inequalities discussed 
in~\eqref{red:proper-local} and below.

The existence problem has two parts: finding such proper
boundary data, and controlling what their (discrete) holomorphic extensions do
in the interior. The main theorem here settles the first part for every
positive weighting under the boundary matching hypotheses~\eqref{main:matching}.
The second part gives nonoverlapping, possibly collapsed face images
under the same hypotheses. It follows by a reduction to the connected
matching-covered component containing the outer boundary.
For connected matching-covered graphs, generic weightings give nonzero
edges; positive area of all faces of degree at least three additionally
requires the local matching condition stated below.
The results of~\cite{galashin2024amplituhedra-I} turned out to be particularly 
useful for the second part of the theorem.

\subsection{The matching hypotheses and the main theorem}

Let the outer boundary of $G$ be the simple counterclockwise cycle
$w_1,b_1,\ldots,w_n,b_n$, with $n\ge2$, and let
$H=G-V(\partial G)$ be its induced interior graph. Our boundary
nondegeneracy condition is
\begin{equation}\label{main:matching}
 H\text{ has a perfect matching},\qquad
 G[V(H)\cup\{w_i,b_j\}]\text{ has a perfect matching for every }i,j.
\end{equation}
The empty graph is understood to have a perfect matching. This condition
involves only unweighted matching feasibility, and does not depend on
which positive weights are prescribed.

We call $G$ \emph{matching-covered}, or a \emph{dimer graph}, if it has a
perfect matching and every edge occurs in some perfect matching.
An \emph{almost perfect matching} of the leaf-augmented graph $\Gamma$
covers every original vertex of $G$ once and each boundary leaf at most
once. When vertices are deleted, the same convention applies to those
that remain. For the strict interior conclusion we use the following
additional condition:
\begin{equation}\label{main:corner}
 \begin{gathered}
 \text{For each }v\in V(H)\text{ with }\deg_G(v)\ge3,\text{ there are
 consecutive distinct neighbors }u,u'\text{ of }v\\
 \text{such that }\Gamma-\{u,u'\}\text{ has an almost perfect matching}.
 \end{gathered}
\end{equation}
Here consecutive refers to the cyclic order of edges at $v$ in the
planar drawing. The two neighbors have the same color. Equivalently,
one can delete $u,u'$ and a suitable set of original boundary vertices
so that the remaining induced subgraph of $G$ has a perfect matching:
the vertices covered by leaf edges are precisely that additional
boundary set. Thus \eqref{main:corner}, too, is a condition expressed
entirely in matching combinatorics.

We use the following terminology for degeneracies. A realization is
\emph{nonstrictly proper} if its face images are convex, possibly
collapsed, and have no overlapping two-dimensional interiors.
For connected matching-covered graphs, the realizations below are
limits of planar embeddings on the one-skeleton. In the full generality
of \eqref{main:matching}, the conclusion concerns the dual edge
realization and the polygons surrounding primal vertices; components
away from the boundary may collapse to points. In particular, for a
disconnected primal graph we do not require its full dual to be a
cell decomposition of a disk.
It is \emph{strictly proper} if, in addition, every face of degree at
least three has positive area and every face of degree two is a nonzero
segment. Collinear successive sides of a positive-area convex polygon
are allowed. A perfect boundary retains all the strict inward-angle
conditions and winds once even when interior faces collapse.

\begin{theorem}\label{main:theorem}
Assume \eqref{main:matching}.
\begin{enumerate}
 \item For every positive weighting of $G$, there exist
 $\alpha,\beta\in\mathbb C^n$ such that the Coulomb gauges
 \[
 \mathcal F^\circ(w)=\sum_{i=1}^n\beta_iK^{-1}(b_i,w),\qquad
 \mathcal F^\bullet(b)=\sum_{i=1}^n\alpha_iK^{-1}(b,w_i)
 \]
 have algebraically perfect proper boundary data: after normalization,
 the lifted boundary lies in \eqref{geo:null-slice}, its inward directions
 satisfy the strict inequalities \eqref{red:proper-local}, and its
 projected boundary winds once counterclockwise. No genericity
 assumption on weights or additional interior nondegeneracy condition
 is required for this assertion.
 \item These gauges can be chosen so that the resulting realization
 of $G^*$ is nonstrictly
 proper with a perfect boundary, for every positive weighting.
 \item If $G$ is connected and matching-covered and
 \eqref{main:corner} holds, then for generic
 positive weights the realization is strictly proper. In particular,
 faces of degree at least three are positive-area convex polygons and
 faces of degree two are nonzero segments.
\end{enumerate}
Here generic means outside a proper real algebraic exceptional set in
the positive edge-weight space.
\end{theorem}

Conclusions (1)--(2) hold under exactly \eqref{main:matching}, with no
genericity requirement. Lemma~\ref{core:lemma} explains how the full
gauges collapse all edge forms outside the boundary component of
allowed edges. Connectedness and the matching-covered assumption are
used only for the strict conclusion (3).
The extra condition \eqref{main:corner} removes faces forced to be flat
by the graph: Proposition~\ref{geo:corner-criterion} shows its necessity
for the stated generic positive-area conclusion.

\subsection{Outline of the proof}
Section~\ref{red:section} eliminates $\alpha$ and identifies the remaining
equation with the critical-point equation of a real functional $F_A$ on
an open subset $\Omega_A$ of the oriented Grassmannian of two-planes.
Positivity of two planes encodes all strict local boundary conditions
and winding one. That section also explains the extension to the
interior and the role of \eqref{main:corner}.
Section~\ref{con:section} proves that critical points cannot approach
the boundary of $\Omega_A$ and that their total index is an integer
$I_n$ depending only on $n$. Section~\ref{sec:prism} computes
\[
 I_n\equiv(-1)^{n-1}\pmod n,
\]
using the uniform prism and its cyclic symmetry. This congruence makes
the index nonzero and supplies the critical point. No uniqueness or
extremum property of $F_A$ is required.

For context, \cite{KLRR} introduced the Coulomb-gauge construction
and treated the quadrilateral-boundary existence problem. Degeneracy
qualifications for the general statement of that result are discussed
in \cite[Remark~1.5]{galashin2024amplituhedra-I} and
\cite[Example~2.5, footnote~6]{galashin2026amplituhedra-II}. Galashin proves existence
of t-embeddings for all positive weights under a surplus condition,
and gives a precise correspondence between positive boundary planes
and t-immersions \cite[Theorem~1.3, Corollary~1.13]{galashin2024amplituhedra-I}.
For perfect t-embeddings, his Corollary~9.17 gives existence for
\emph{some} weights in specified matching strata; it does not assert
existence at every prescribed weighting. The fixed-weight distinction
is explicit in his Question~9.19 and Remark~9.24. The new boundary
index argument in this paper addresses prescribed positive weights.

\section{From boundary gauges to a critical point on a Grassmannian}
\label{red:section}

We first express the boundary of a Coulomb-gauge construction using only
an $n\times n$ block of the inverse Kasteleyn matrix. We then eliminate
one of the two boundary coefficient vectors. The resulting conditions
consist of one equation and strict geometric inequalities. In a canonical
real vertex gauge, the inequalities are precisely positivity of two
oriented two-planes. Finally, we identify the equation as the critical-point
equation of a real function on their common domain. This section proves
a reduction to \emph{proper boundary data}; the final subsections
control the extended gauges and explain both collapsed and strictly
proper interior realizations.

\subsection{Boundary sources and the inverse Kasteleyn matrix}

Let $\mathsf W,\mathsf B$ denote the white and black vertex sets.
We use a real Kasteleyn matrix $K$ with rows indexed by $\mathsf W$,
columns indexed by $\mathsf B$, and signed edge entries
$K_e$ of absolute value equal to the prescribed positive edge weight.
Thus the nonzero monomials in $\det K$ have the same sign.
Write $Z(J)$ for the weighted perfect-matching partition function of a
subgraph $J$, with $Z(\varnothing)=1$.
The interior graph $H$ has a perfect matching by hypothesis; combining
one with either alternating matching of the outer cycle shows that $G$
has a perfect matching. Hence $|\det K|=Z(G)>0$.

The boundary measurement matrix is
\begin{equation}\label{red:A}
 A_{ij}=K^{-1}(b_i,w_j),\qquad 1\le i,j\le n.
\end{equation}
Its row index is a boundary black vertex and its column index a boundary
white vertex. In particular, transposes in the following formulas are
ordinary transposes, not adjoints.

\begin{lemma}[Boundary minors and a canonical sign gauge]
\label{red:boundary-signs}
The matrix $A$ is invertible. After multiplying rows and columns of $K$
by suitable real signs, its boundary block satisfies
\begin{equation}\label{red:canonical-A}
 A_{ij}>0\quad(i\ge j),\qquad A_{ij}<0\quad(i<j).
\end{equation}
Every boundary-cycle edge belongs to a perfect matching and satisfies
\begin{equation}\label{red:edge-sign}
 K(w_j,b_i)A_{ij}>0.
\end{equation}
\end{lemma}
\begin{proof}
If $I,J\subset\{1,\ldots,n\}$ have the same cardinality, Jacobi's
complementary-minor identity gives
\begin{equation}\label{red:boundary-minor}
 |\det A_{I,J}|=
 \frac{Z(G-\{b_i:i\in I\}-\{w_j:j\in J\})}{Z(G)}.
\end{equation}
To justify the absence of cancellation in the numerator, compare two
matchings of the deleted graph. Their symmetric difference is a union
of alternating simple cycles. All deleted vertices lie on the original
outer boundary and outside each surviving cycle, so the Kasteleyn sign
comparison is the same as in the original graph. All determinant
monomials of the restricted matrix therefore have one sign.
Taking $I=J=\{1,\ldots,n\}$ gives
$|\det A|=Z(H)/Z(G)>0$.

Deleting any boundary white vertex and any boundary black vertex leaves
two even paths of the outer cycle, allowing empty paths. Their unique
matchings, together with a matching of $H$, show that every entry of $A$
is nonzero. Similarly, each boundary edge extends to an alternating
outer-cycle matching and then to a matching of $G$.
Differentiation of the determinant with respect to a boundary edge gives
\[
 K(w_j,b_i)K^{-1}(b_i,w_j)
 =\mathbb P\{w_jb_i\text{ belongs to the random perfect matching}\}>0,
\]
which proves \eqref{red:edge-sign}.

For clarity, the full sign pattern can be obtained without choosing
weights specially. Normalize the signs of $K(w_i,b_i)$ to be positive
and those of $K(w_{i+1},b_i)$, $i<n$, to be negative. These choices fix
a spanning path of the outer cycle. Comparing the two alternating
cycle matchings, completed by the same matching of $H$, forces
$K(w_1,b_n)>0$ as well. The matrix of the bare weighted cycle consequently
has positive diagonal, negative subdiagonal, and positive top-right
entry. Its inverse is positive on and below the diagonal and negative
above it: write that matrix as $P(I-L)$, where $P$ is positive diagonal,
$L$ has positive subdiagonal and negative wrap entry, and $L^n=-aI$ with
$a>0$. Then
\[
 (I-L)^{-1}=\frac{I+L+\cdots+L^{n-1}}{1+a}
\]
has exactly the asserted signs. For each cofactor of the original $K$,
choose the matching consisting of a fixed matching of $H$ and the two
remaining outer paths. Comparing it with a full outer-cycle matching
and the same matching of $H$ gives exactly the bare-cycle cofactor
sign. Sign coherence makes this the sign of the entire cofactor.
Thus \eqref{red:canonical-A} holds.
\end{proof}

An invertible real diagonal change $A\mapsto UAV$ does not change the
boundary problem: replace $\beta$ by $U^{-1}\beta$ and $\alpha$ by
$V^{-1}\alpha$. The boundary increments below are unchanged, and the
specified inward directions are multiplied by positive factors.
We may therefore use \eqref{red:canonical-A} whenever positivity is
needed.

For coefficient vectors $\alpha,\beta\in\mathbb C^n$, define functions
on all white and black vertices by
\begin{equation}\label{red:extended-gauges}
 \mathcal F^\circ(w)=\sum_{i=1}^n\beta_iK^{-1}(b_i,w),\qquad
 \mathcal F^\bullet(b)=\sum_{i=1}^n\alpha_iK^{-1}(b,w_i).
\end{equation}
Matrix multiplication gives their source equations explicitly:
\begin{align}
 \sum_b K(w,b)\mathcal F^\bullet(b)
 &=\begin{cases}\alpha_i,&w=w_i,\\0,&w\notin\partial G,\end{cases}
 \label{red:white-source}\\
 \sum_w K(w,b)\mathcal F^\circ(w)
 &=\begin{cases}\beta_i,&b=b_i,\\0,&b\notin\partial G.\end{cases}
 \label{red:black-source}
\end{align}
Put
\begin{equation}\label{red:c-d}
 c=A^T\beta,\qquad d=A\alpha.
\end{equation}
Then $c_i=\mathcal F^\circ(w_i)$ and
$d_i=\mathcal F^\bullet(b_i)$ are their boundary values.
The source equations are precisely the closure equations for the
Coulomb-gauge edge forms at the interior vertices.

\subsection{The lifted boundary and its properness conditions}

For $b,a\in\mathbb C$, introduce the null vector
\[
 Q(b,a)=(ba,\overline b\,a)\in\mathbb C^{1,1},
 \qquad |ba|^2-|\overline b\,a|^2=0.
\]
Let $\Theta_k=(z_k,w_k)$ denote the $2n$ boundary vertices of the
origami lift, with cyclic indices. Summing the edge forms around a
boundary white or black vertex, using
\eqref{red:white-source}--\eqref{red:black-source}, gives
\begin{equation}\label{red:boundary-increments}
 \Theta_{2i}-\Theta_{2i-1}=Q(c_i,\alpha_i),\qquad
 \Theta_{2i}-\Theta_{2i+1}=Q(\beta_i,d_i).
\end{equation}
These increments close: their first coordinates have equal sums
$\sum_i c_i\alpha_i=\beta^TA\alpha=\sum_i\beta_i d_i$, and their
second coordinates have equal sums
$\sum_i\overline c_i\alpha_i=\overline\beta^TA\alpha
=\sum_i\overline\beta_i d_i$.
Thus the boundary lift is defined up to translation.

The inward dual edge at the even boundary vertex has direction
$-K(w_i,b_i)Q(c_i,d_i)$; the one at the following odd boundary vertex
has direction $K(w_{i+1},b_i)Q(c_{i+1},d_i)$.
Equation~\eqref{red:edge-sign} permits us to discard positive lengths
and use the equivalent directions
\begin{equation}\label{red:inward}
 \mathcal I_{2i}=-\operatorname{sgn}(A_{ii})Q(c_i,d_i),\qquad
 \mathcal I_{2i+1}=\operatorname{sgn}(A_{i,i+1})Q(c_{i+1},d_i).
\end{equation}
At the wrap, $i+1=1$ and the indices on $A$ are cyclic.
These are inward directions; using outward directions reverses the
inequalities below.

The target surface for a normalized perfect boundary is
\begin{equation}\label{red:target}
 \mathcal Q=\{(z,x+\mathrm i):x\in\mathbb R, |z|^2-x^2=1\}.
\end{equation}
We call the boundary data \emph{algebraically perfect and proper} if,
after an affine Lorentz isometry applied also to directions by its
linear part, every $\Theta_k$ belongs to $\mathcal Q$ and, writing
$\iota_k$ for the first coordinate of $\mathcal I_k$,
\begin{equation}\label{red:proper-local}
 \operatorname{Im}\bigl((z_{k+1}-z_k)\overline{\iota_k}\bigr)<0,
 \qquad
 \operatorname{Im}\bigl((z_{k-1}-z_k)\overline{\iota_k}\bigr)>0.
\end{equation}
We also require the projected closed polygon to avoid the origin and
have winding number one counterclockwise. These conditions concern the
boundary polygon and its incident directions. They do not, by themselves,
assert injectivity or nondegeneracy of the interior construction.

\subsection{Eliminating one coefficient vector}

Throughout this subsection indices are cyclic modulo $n$. For complex
numbers define the real alternating form
\[
 [u,v]=\operatorname{Im}(\overline u v).
\]
Given $\beta$, let $c=A^T\beta$ and define
\begin{equation}\label{red:mixed}
 \delta_i=[c_i,\beta_i],\qquad
 \varepsilon_i=[c_{i+1},\beta_i].
\end{equation}
When these numbers are nonzero, set
\begin{equation}\label{red:DE}
 D_i=\frac{[\beta_{i-1},\beta_i]}{\delta_i\varepsilon_{i-1}},\qquad
 E_i=\frac{[c_i,c_{i+1}]}{\delta_i\varepsilon_i},
\end{equation}
and
\begin{equation}\label{red:XY}
 X_i=-\frac{\operatorname{Re}(\overline c_i\beta_i)}{\delta_i},
 \qquad
 Y_i=-\frac{\operatorname{Re}(\overline c_{i+1}\beta_i)}{\varepsilon_i}.
\end{equation}

\begin{proposition}[One-vector boundary criterion]\label{red:criterion}
Algebraically perfect proper boundary gauges exist if and only if there
is a vector $\beta$ for which the quantities in
\eqref{red:mixed}--\eqref{red:XY} are defined and satisfy
\begin{align}
 &D_i>0,\qquad E_i>0,\label{red:DE-positive}\\
 &A\operatorname{diag}(D_i)c=\operatorname{diag}(E_i)\beta,
 \label{red:critical-equation}\\
 &A_{ii}\delta_i<0,\qquad A_{i,i+1}\varepsilon_i>0,
 \label{red:local-signs}\\
 &\sum_{i=1}^n(\arctan X_i-\arctan Y_i)=\pi.
 \label{red:arctan}
\end{align}
Here $\arctan$ takes values in $(-\pi/2,\pi/2)$.
Given such a vector, take $\alpha_i=D_ic_i$ and use the vertices
\begin{equation}\label{red:vertices}
 \Theta_{2i}=\left(-\frac{c_i\beta_i}{\delta_i},X_i+\mathrm i\right),
 \qquad
 \Theta_{2i+1}=\left(-\frac{c_{i+1}\beta_i}{\varepsilon_i},Y_i+\mathrm i\right).
\end{equation}
They already belong to $\mathcal Q$, so no additional isometry is needed.
\end{proposition}

\begin{proof}
We first explain why the normalization by an isometry can be absorbed
into the gauges when proving necessity. Under the real-linear
identification
\[
 (z,w)=(x+\mathrm iy,u+\mathrm iv)\longmapsto
 M(z,w)=\begin{pmatrix}x+u&y+v\\-y+v&x-u\end{pmatrix},
\]
one has $\det M=|z|^2-|w|^2$ and
\[
 M(Q(r+\mathrm is,p+\mathrm iq))
 =2\begin{pmatrix}r\\-s\end{pmatrix}\begin{pmatrix}p&q\end{pmatrix}.
\]
The two families of maximal linear subspaces of rank-one matrices fix,
respectively, the left and the right factor line. A determinant-preserving
linear map either preserves both families or interchanges them. In the
first case it has the form $M\mapsto LMR$; in the second it has the form
$M\mapsto LM^TR$, with $\det L\det R=1$.
Here is a direct justification of this familiar rank-one fact: the images
of the four matrix units fix two left and two right factor lines; the
images of the matrix units therefore have the form
$\lambda_{ij}u_i v_j^T$, where $u_1,u_2$ and $v_1,v_2$ are independent.
The image of $(e_1+e_2)(e_1+e_2)^T$ has rank one, so
$\lambda_{11}\lambda_{22}=\lambda_{12}\lambda_{21}$. Thus the four
nonzero scalars factor as $\lambda_{ij}=r_i s_j$. Absorbing them into
$L,R$ proves the claim. Transposition handles the family-interchanging
case.
Consequently a family-preserving Lorentz map acts by independent
invertible real-linear transformations on the two arguments of $Q$.
These transformations commute with $A$, which is real, and therefore
act simultaneously on all increments and directions
\eqref{red:boundary-increments}--\eqref{red:inward}.
The isometry $(z,w)\mapsto(z,-\overline w)$ interchanges the two
families, preserves $\mathcal Q$, and leaves all first coordinates
unchanged; indeed it sends $Q(b,a)$ to $Q(\mathrm ia,-\mathrm ib)$.
Postcomposing with it if necessary handles the other case. Translations
are absorbed into the choice of vertices. Thus it suffices to analyze
gauges whose boundary vertices already lie on $\mathcal Q$.

Write $d=A\alpha$. Since every second-coordinate increment is real,
\eqref{red:boundary-increments} implies
\[
 \alpha_i=D_i c_i,\qquad d_i=E_i\beta_i
\]
for real numbers $D_i,E_i$. At this stage these letters denote real
multipliers; we will derive \eqref{red:DE} shortly. Strictness in
\eqref{red:proper-local} excludes zero edges, so these multipliers and
their factors are nonzero.

Consider a nonzero $c_i$-edge through $(z,x+\mathrm i)$, whose direction
is $(D_i c_i^2,D_i|c_i|^2)$. Subtract the equations
$|z|^2-x^2=1$ at its two endpoints. Since the direction is null, the
quadratic terms cancel and give
\[
 \operatorname{Re}\left(z\frac{\overline{c_i}^{\,2}}{|c_i|^2}\right)=x.
\]
The same null equation now gives
\[
 z\frac{\overline{c_i}^{\,2}}{|c_i|^2}=x+\mathrm i\sigma,
 \qquad \sigma\in\{1,-1\}.
\]
Thus the first-coordinate line is tangent to the unit circle. At a
vertex shared with a $\beta_i$-edge the two directions cannot be
parallel: otherwise the inward direction would be parallel to both,
contradicting \eqref{red:proper-local}. Hence $\delta_i\ne0$.
The imaginary sign for the $\beta_i$-line is $-\sigma$; if it were the
same, the two displayed tangent-line equations would coincide.
Solving the two equations yields
\[
 z=\sigma\frac{c_i\beta_i}{\delta_i},\qquad
 x=\sigma\frac{\operatorname{Re}(\overline c_i\beta_i)}{\delta_i}.
\]
Applying the same argument at the odd vertices shows
$\varepsilon_i\ne0$. Propagating along the edges shows that the same
$\sigma$ occurs on every $c$-line, and $-\sigma$ on every $\beta$-line.

Each projected inward vector is now a nonzero real multiple of its
vertex. Put $e_k=z_{k+1}-z_k$ and
$f_k=\operatorname{Im}(e_k\overline z_k)$.
Because
$\operatorname{Im}(e_{k-1}\overline z_k)=f_{k-1}$,
the two inequalities at vertex $k$ say that $f_k$ and $f_{k-1}$ have the
same nonzero sign. Along a tangent line the argument changes with this
sign. Winding number one therefore forces every $f_k>0$.
On the two alternating kinds of oriented edges this reads
\[
 f_{2i-1}=-\sigma D_i|c_i|^2>0,\qquad
 f_{2i}=-\sigma E_i|\beta_i|^2>0.
\]
The affine isometry $(z,w)\mapsto(z,-w+2\mathrm i)$ preserves
$\mathcal Q$ and all projected data. On gauges it is implemented by
$\beta\mapsto\mathrm i\beta$, $\alpha\mapsto-\mathrm i\alpha$;
it changes the signs of $\sigma,D_i,E_i$. We may thus arrange
$\sigma=-1$ and $D_i,E_i>0$. This gives exactly
\eqref{red:vertices}.

For the remaining computations, the two elementary determinant identities
are
\begin{equation}\label{red:vector-identities}
 \frac{\beta_i}{\delta_i}-\frac{\beta_{i-1}}{\varepsilon_{i-1}}
 =-D_i c_i,\qquad
 \frac{c_i}{\delta_i}-\frac{c_{i+1}}{\varepsilon_i}
 =-E_i\beta_i,
\end{equation}
where $D_i,E_i$ are now the explicit expressions in \eqref{red:DE}.
For example, multiplying the first identity by
$\delta_i\varepsilon_{i-1}$ reduces it to
\[
 \beta_i[c_i,\beta_{i-1}]-\beta_{i-1}[c_i,\beta_i]
 =-[\beta_{i-1},\beta_i]c_i.
\]
The second follows from the same three-vector determinant identity.
Using \eqref{red:vertices} and \eqref{red:vector-identities} gives
\begin{align}
 z_{2i}-z_{2i-1}&=D_i c_i^2,&
 X_i-Y_{i-1}&=D_i|c_i|^2,\\
 z_{2i}-z_{2i+1}&=E_i\beta_i^2,&
 X_i-Y_i&=E_i|\beta_i|^2.
 \label{red:edge-identities}
\end{align}
Thus the multipliers previously introduced really are \eqref{red:DE},
and $d=A\alpha$ is exactly \eqref{red:critical-equation}.

Substitution into \eqref{red:inward} gives the projected inward vectors
\[
 \iota_{2i}=\operatorname{sgn}(A_{ii})E_i\delta_i z_{2i},\qquad
 \iota_{2i+1}=-\operatorname{sgn}(A_{i,i+1})E_i\varepsilon_i z_{2i+1}.
\]
As $f_k>0$, inequalities \eqref{red:proper-local} hold precisely when
both displayed real multipliers are negative. This is
\eqref{red:local-signs}.
Finally rotate a $c_i$-line to $z=x-\mathrm i$. Along its oriented
segment $x$ increases from $Y_{i-1}$ to $X_i$, contributing
$\arctan X_i-\arctan Y_{i-1}$ to the argument. A following
$\beta_i$-line rotates to $z=x+\mathrm i$ and is traversed with
$x$ decreasing from $X_i$ to $Y_i$, contributing
$\arctan X_i-\arctan Y_i$.
Summing gives a total argument change
$2\sum_i(\arctan X_i-\arctan Y_i)$, proving \eqref{red:arctan}.

Conversely, suppose the listed conditions hold. The identity
\[
 |c_i\beta_i|^2-
 \operatorname{Re}(\overline c_i\beta_i)^2=\delta_i^2
\]
and its odd counterpart put all vertices \eqref{red:vertices} on
$\mathcal Q$. The edge identities and
\eqref{red:critical-equation} give precisely the prescribed increments
with $\alpha_i=D_ic_i$. Positivity gives increasing argument along every
edge, and \eqref{red:arctan} gives winding one. The radial formulas
for the inward vectors and \eqref{red:local-signs} give both strict
properness inequalities. This proves sufficiency.
\end{proof}

\subsection{Proper boundary data and positive two-planes}

A rank-two vector $\beta\in\mathbb C^n$ represents an oriented real
two-plane: take the row span, with its ordered row orientation, of
\[
 B=\begin{pmatrix}\operatorname{Re}\beta_1&\cdots&\operatorname{Re}\beta_n\\
                 \operatorname{Im}\beta_1&\cdots&\operatorname{Im}\beta_n
   \end{pmatrix}.
\]
Its ordered $2\times2$ minors are $[\beta_i,\beta_j]$, $i<j$.
Two such matrices represent the same oriented plane exactly when they
differ by left multiplication by a real $2\times2$ matrix with positive
determinant. Let $\operatorname{Gr}^{\mathrm{or}}(2,n)$ denote this
oriented Grassmannian, and let $\operatorname{Gr}_{>0}(2,n)$ be the set
where every ordered minor is positive. It has real dimension $2n-4$.
Since $A$ is real, the columns of $BA$ represent $c=A^T\beta$.
Define
\begin{equation}\label{red:Omega}
 \Omega_A=\{L\in\operatorname{Gr}_{>0}(2,n):
                   LA\in\operatorname{Gr}_{>0}(2,n)\}.
\end{equation}

\begin{proposition}[The admissible domain]\label{red:positive-domain}
In the canonical sign gauge \eqref{red:canonical-A}, the strict
conditions \eqref{red:DE-positive}, \eqref{red:local-signs}, and winding
one are equivalent to membership in $\Omega_A$.
Thus the geometry in the one-vector criterion is imposed exactly by
positivity of $B$ and $BA$; the remaining condition is
\eqref{red:critical-equation}.
\end{proposition}
\begin{proof}
For a positive plane $B$, expansion gives
\[
 \delta_i=\sum_j A_{ji}[\beta_j,\beta_i]<0.
\]
Indeed, for $j<i$ the first factor is negative and the bracket positive;
for $j>i$ the first factor is positive and the bracket negative.
The same calculation gives $\varepsilon_i<0$ for $i<n$ and
$\varepsilon_n=[c_1,\beta_n]>0$. The local sign tests therefore hold.
If $BA$ is also positive, the numerators and denominators in
\eqref{red:DE} have matching signs, including at the wrap, so all
$D_i,E_i$ are positive.

To keep track of the winding and prove the converse, extend both
sequences \emph{antiperiodically}:
$\beta_{i+n}=-\beta_i$, $c_{i+n}=-c_i$.
The wrap brackets change sign, but $D,E$, the vertices, and the
functional introduced below do not change. All local conditions become
\begin{equation}\label{red:antiperiodic-local}
 [c_i,\beta_i]<0,\quad[c_{i+1},\beta_i]<0,\quad
 [\beta_i,\beta_{i+1}]>0,\quad[c_i,c_{i+1}]>0
\end{equation}
for every integer $i$.
Choose argument lifts $C_i$ of $c_i$ so that
$0<C_{i+1}-C_i<\pi$. The two mixed inequalities uniquely specify a
lift $B_i$ of the argument of $\beta_i$ with
\[
 C_{i+1}-\pi<B_i<C_i.
\]
The intervals for consecutive indices give
$-\pi<B_{i+1}-B_i<\pi$. Since the corresponding bracket is positive,
actually $0<B_{i+1}-B_i<\pi$.
If $C_{i+n}=C_i+m\pi$, antiperiodicity makes $m$ odd and positivity
makes it positive. The defining intervals force
$B_{i+n}=B_i+m\pi$ as well.
The reconstructed vertex arguments have consistent lifts
\[
 \arg z_{2i}=C_i+B_i,\qquad
 \arg z_{2i+1}=C_{i+1}+B_i.
\]
Every consecutive increment lies in $(0,\pi)$, and all increments over
one circuit sum to $2m\pi$. Since the segments are tangent to the unit
circle, these increments equal their actual argument changes.
The winding number is therefore $m$.

If $B$ and $BA$ are positive, their column directions each traverse one
half-turn, so $m=1$. Conversely, winding one forces $m=1$; every ordered
pair of columns is then separated by an angle strictly between zero and
$\pi$. Thus all ordered minors of $B$ and $BA$ are positive. This proves
both implications.
\end{proof}

For later use, these boundary polygons are simple. Along each edge
the polar argument increases strictly, and in the admissible case
its total increase is $2\pi$. The polygon is therefore a radial graph
over the circle: each ray meets it once. This supplies the simplicity
needed in the interior extension argument.

\subsection{The variational equation}

On the open set where the mixed brackets in \eqref{red:mixed} are nonzero,
define
\begin{equation}\label{red:F}
 F_A(\beta)=\sum_{i=1}^n\log|\delta_i|
                 -\sum_{i=1}^n\log|\varepsilon_i|.
\end{equation}
It is a smooth real-valued function. A common real-linear map
$L:\mathbb C\to\mathbb C$ multiplies every bracket by $\det L$.
The $n$ numerator and $n$ denominator factors cancel, so $F_A$ is
invariant under every invertible such map. In particular it descends
to a smooth function on $\Omega_A\subset\operatorname{Gr}^{\mathrm{or}}(2,n)$.
Nonzero mixed brackets imply real rank two: if all $\beta_i$ lay on one
real line, all $c_i$ would lie on it too and every mixed bracket would
vanish.

\begin{proposition}[The critical-point reduction]\label{red:variational}
For any variation $\eta\in\mathbb C^n$,
\begin{equation}\label{red:gradient}
 dF_A(\beta)[\eta]
 =\sum_i\left[\eta_i,
 E_i\beta_i-(A\operatorname{diag}(D_i)c)_i\right].
\end{equation}
Consequently the critical points of $F_A$ on $\Omega_A$ are exactly the
vectors satisfying \eqref{red:critical-equation}, modulo the common
orientation-preserving real-linear action. Every such point gives
algebraically perfect proper boundary gauges by
$\alpha_i=D_i c_i$ and \eqref{red:vertices}.
\end{proposition}
\begin{proof}
The variation of $c$ is $A^T\eta$. Differentiating each logarithm and
then reindexing the terms involving $c_{i+1}$ gives
\begin{align*}
 dF_A[\eta]
 &=\sum_i\left[(A^T\eta)_i,
           \frac{\beta_i}{\delta_i}-
           \frac{\beta_{i-1}}{\varepsilon_{i-1}}\right]
   +\sum_i\left[\frac{c_i}{\delta_i}-
           \frac{c_{i+1}}{\varepsilon_i},\eta_i\right]\\
 &=-\sum_i[(A^T\eta)_i,D_i c_i]
       +\sum_i[\eta_i,E_i\beta_i]\\
 &=\sum_i[\eta_i,E_i\beta_i-(A\operatorname{diag}(D_i)c)_i].
\end{align*}
The second line uses \eqref{red:vector-identities}; the third uses that
$A$ is real. Nondegeneracy of $[\cdot,\cdot]$ proves that the derivative
vanishes for all $\eta$ exactly when
\eqref{red:critical-equation} holds. The quotient projection from
rank-two matrices to the oriented Grassmannian is a submersion, and
$F_A$ is constant on its fibers. Therefore criticality upstairs is
also equivalent to criticality of the descended function.
The reconstruction now follows from Propositions~\ref{red:criterion}
and~\ref{red:positive-domain}.
\end{proof}

For $n=2$ this already proves existence. Indeed, the canonical matrix
has the form $A=\left(\begin{smallmatrix}a&-b\\c&d\end{smallmatrix}\right)$
with $a,b,c,d>0$, so $\det A=ad+bc>0$. The positive oriented
Grassmannian $\operatorname{Gr}_{>0}(2,2)$ is a single point, and $A$
preserves its orientation. Hence $\Omega_A$ is that point, where every
smooth function is critical. We may therefore assume $n\ge3$ in the
index argument.

At this point the boundary existence problem has become concrete:
prove that $F_A$ has a critical point in the open set $\Omega_A$.
The next section constructs an index protected from the boundary of
this set and shows that it is independent of the graph and its weights.
The uniform-prism calculation will show that this index is nonzero.

\subsection{From the boundary solution to an interior realization}
\label{geo:upgrade}
We now state precisely which interior conclusions follow from the
boundary solution. The input is a critical point in
$\Omega_A$, so that the notation of Proposition~\ref{red:criterion}
applies:
\[
 c=A^T\beta,\qquad \alpha_i=D_ic_i,\qquad
 d=A\alpha,\qquad d_i=E_i\beta_i,\qquad D_i,E_i>0.
\]
The extensions \eqref{red:extended-gauges} solve the Coulomb equations.
Their boundary values and sources are nonzero, and their boundary
primitive has the null-slice, angle, and winding properties already
proved. Interior nonvanishing is a separate question.

An \emph{almost perfect matching} (APM) of the leaf-augmented graph
$\Gamma$ is a matching covering every interior vertex exactly once;
boundary leaves may be uncovered. For a set $X$ of vertices, an APM
of $\Gamma\setminus X$ is interpreted in the same way, with surviving
original vertices still interior. Define
\begin{equation}\label{geo:surplus}
 k_{\min}(\Gamma)=\min\left\{
 \min_{\varnothing\ne B_0\subset\mathsf B}
       (|N_\Gamma(B_0)|-|B_0|),\quad
 \min_{\varnothing\ne W_0\subset\mathsf W}
       (|N_\Gamma(W_0)|-|W_0|)
                         \right\}.
\end{equation}
The sets in these minima contain original vertices, which are the
interior vertices of $\Gamma$; their neighborhoods may include leaves.
This is the surplus of \cite[Equation~(1.3)]{galashin2024amplituhedra-I}.

\begin{lemma}\label{geo:surplus-one}
If $G$ is connected and every edge belongs to a perfect matching, then
$k_{\min}(\Gamma)\ge1$.
\end{lemma}
\begin{proof}
Hall's inequality gives $|N_G(B_0)|\ge|B_0|$ for every black set $B_0$.
If equality holds for a nonempty proper set, every perfect matching
pairs $B_0$ with all of $N_G(B_0)$. Therefore no edge between
$N_G(B_0)$ and $\mathsf B\setminus B_0$ is allowed. By the hypothesis
on edges, no such edge exists; by definition no edge joins $B_0$ to
$\mathsf W\setminus N_G(B_0)$. This contradicts connectedness.
Thus proper nonempty sets have $|N_G(B_0)|\ge|B_0|+1$.
For $B_0=\mathsf B$, the $n$ white boundary leaves give
$|N_\Gamma(B_0)|=|B_0|+n$. The proof for white sets is identical.
\end{proof}

\paragraph{The boundary-plane dictionary.}
The orientation conventions in the correspondence theorem matter:
Galashin labels disk boundary vertices \emph{clockwise}, whereas our
original cycle is counterclockwise. Number the leaves by
\[
 u_{2j-1}=\text{the white leaf attached to }b_i,
 \qquad
 u_{2j}=\text{the black leaf attached to }w_i,
 \qquad i=n+1-j.
\]
Set $t_i=(-1)^{n-i}$ and give both leaf edges of the pair $i$ weight one
and Kasteleyn sign $t_i$. This extends our canonical Kasteleyn signs
to the boundary convention in \cite[Definition~2.8]{galashin2024amplituhedra-I}.
Indeed the boundary face between the two leaves of a pair has sign
product $t_i^2\operatorname{sgn}K(w_i,b_i)=1$, and the next boundary
face has sign product
$t_it_{i-1}\operatorname{sgn}K(w_i,b_{i-1})=1$ for $i>1$.
The final face has the prescribed exceptional sign
$(-1)^{n-1}$.
Extend the gauges to leaves by
\[
 \mathcal F^\circ(u_{2j-1})=-t_i\beta_i,
 \qquad
 \mathcal F^\bullet(u_{2j})=-t_i\alpha_i.
\]
Now the holomorphicity equations hold at every original vertex.

Identify a complex number with its column $(\operatorname{Re}z,
\operatorname{Im}z)^T$. The two boundary matrices in the correspondence
are
\begin{equation}\label{geo:dictionary}
 \begin{aligned}
 \lambda_{2j-1}&=t_i\beta_i,&
 \lambda_{2j}&=t_ic_i,\\
 \widetilde\lambda_{2j-1}&=-t_i\overline{d_i},&
 \widetilde\lambda_{2j}&=t_i\overline{\alpha_i},
 \qquad i=n+1-j.
 \end{aligned}
\end{equation}
These formulas follow directly from the boundary-restriction convention
in \cite[Equation~(2.9)]{galashin2024amplituhedra-I}: take the alternating sign of
that restriction, and reverse the imaginary coordinate of the black
holomorphic function as in its Equation~(1.24).
If $C=\operatorname{Meas}(\Gamma,\chi)$ is the $n$-plane whose Pl\"ucker
coordinates are APM partition functions, holomorphic extension gives
\[
 \lambda\subset C,\qquad\widetilde\lambda\subset C^\perp.
\]
One can check their orthogonality directly: since $A$ is real,
\[
 \sum_i c_i\otimes\overline{\alpha_i}
  =\sum_i\beta_i\otimes\overline{d_i},
\]
and this is $\lambda\widetilde\lambda^{\,T}=0$ after substituting
\eqref{geo:dictionary}.

For completeness we verify the strict signs and the winding conditions.
Extend $c,\beta$ antiperiodically. The signs proved in
\eqref{red:antiperiodic-local} say
\[
 [c_i,\beta_i]<0,\qquad[c_i,\beta_{i-1}]<0.
\]
Consequently all consecutive brackets of both matrices in
\eqref{geo:dictionary} are positive. Choose increasing arguments
$\theta_i=\arg\beta_i$ and $\chi_i=\arg c_i$ with
$\theta_{i+n}=\theta_i+\pi$ and $\chi_{i+n}=\chi_i+\pi$.
The mixed signs permit the simultaneous choices
\[
 0<\chi_i-\theta_i<\pi,\qquad
 0<\chi_i-\theta_{i-1}<\pi.
\]
The successive turning angles of $\lambda$ in pair $i$ and between
pair $i$ and pair $i-1$ are
\[
 \chi_i-\theta_i,
 \qquad \pi+\theta_{i-1}-\chi_i.
\]
Their sum over the $n$ decreasing indices is $(n-1)\pi$.
The positive factors $D_i,E_i$ do not change the arguments of
$\widetilde\lambda$; its corresponding turning angles are
\[
 \pi+\theta_i-\chi_i,
 \qquad \chi_i-\theta_{i-1},
\]
which sum to $(n+1)\pi$. Thus the pair has exactly the positivity and
sign-flip conditions of
\cite[Equation~(1.10)]{galashin2024amplituhedra-I}, with parameters $(k,N)=(n,2n)$.

\paragraph{Weak embeddings and generic nonzero edges.}
A \emph{weak embedding}, in the sequential sense used here, means a
realization whose restriction to the one-skeleton is a uniform limit
of restrictions of piecewise-linear embeddings of the disk.
The continuous-family definition in
\cite[Definition~3.2]{galashin2026amplituhedra-II} implies this property. In particular, its faces do not
have overlapping two-dimensional interiors; flat faces and collapsed
edges are allowed. A \emph{weak t-embedding} additionally has the
holomorphic, convexity, and angle properties of that paper.

\begin{proposition}[Interior conclusions]\label{geo:interior-conclusions}
Assume that $G$ is connected and every edge belongs to a perfect
matching, in addition to the boundary matching hypotheses of the main
theorem.
\begin{enumerate}
 \item For every positive weighting, there is a choice of the proper
 boundary gauges supplied by the main theorem whose extension is a
 weak embedding with a perfect boundary. Faces and edges may collapse.
 \item Outside a proper algebraic exceptional set of positive weights,
 every extension of admissible boundary data has nonzero values at
 every vertex. In particular, every original and augmented boundary
 dual edge is a nonzero segment, and the resulting perfect-boundary
 realization is a weak embedding.
 \item If $k_{\min}(\Gamma)\ge2$, the realization is a genuine
 t-embedding with positive-area faces for every positive weighting.
\end{enumerate}
\end{proposition}
\begin{proof}
Lemma~\ref{geo:surplus-one} gives $k_{\min}(\Gamma)\ge1$.
The explicit dictionary above puts the boundary pair in the domain
of the origami-amplituhedron correspondence. Therefore
\cite[Theorem~2.27]{galashin2026amplituhedra-II} makes its holomorphic extension a
weak t-immersion for all weights. Its boundary is the simple tangential
polygon already constructed, so it is a weak t-embedding in that
paper's terminology.

For generic positive weights,
\cite[Corollary~4.26(4)]{galashin2024amplituhedra-I} states that every such holomorphic
extension is nonzero at every vertex. The exceptional set can be chosen
independently of the boundary planes. More explicitly, the weights
admitting admissible boundary data with a zero extended gauge form a
semialgebraic set: the positivity conditions are finite determinant
inequalities, and the source and critical-point equations become
polynomial after clearing their nonzero denominators. Projecting this
set to weight space preserves semialgebraicity. The cited uniform
genericity says that it has empty interior, so it lies in a proper
real algebraic subset. All dual edges are consequently
nonzero, and \cite[Theorem~3.3(2)]{galashin2026amplituhedra-II} says that the realization
is a weak embedding in the topological sense defined above.
The nonnegative exterior turns supplied by the weak immersion
inequalities, together with the total-turn formula of
\cite[Proposition~2.23]{galashin2026amplituhedra-II}, make each face image convex,
possibly flat. Although
we set the added leaf weights to one, this entails no restriction on
genericity: an arbitrary positive leaf weighting can be normalized to
one by vertex gauges at the leaves, without changing weights on $G$.

To obtain the asserted choice at an arbitrary positive weighting,
approximate it by generic positive weightings and choose a boundary
critical point for each. The uniform compactness and boundary exclusion
proved in the next section give a subsequence of these planes converging
to a point of $\Omega_A$, and the critical-point equation persists in
the limit. Normalize two independent gauge coordinates and use the explicit
boundary vertices \eqref{red:vertices} to fix the constants of integration.
Then the reconstructed gauges
and primitives converge, because all their formulas are continuous
on this compact set. Each approximating primitive is a weak embedding;
choose a piecewise-linear embedding within distance $1/r$ of the
$r$th primitive. Their diagonal sequence converges uniformly to the
limiting primitive. Convexity is preserved in this limit. Two
positive-area limiting faces cannot have intersecting interiors:
a common point away from their boundaries would have winding number
one with respect to each approximating face boundary, contradicting
disjointness in a sufficiently close planar embedding.
Hence it is a weak embedding, and its boundary
retains all the strict properness properties. This proves (1).

Under the stronger surplus hypothesis, the correspondence
\cite[Theorem~1.3]{galashin2024amplituhedra-I} gives a genuine t-immersion, including
positive-area convex faces and nonzero edges, directly for every
weighting. Its simple boundary makes it a t-embedding by
\cite[Lemma~6.38]{galashin2024amplituhedra-I}. The null-slice and bisector conditions
already established make it perfect. This proves (3).
\end{proof}

The role of \cite[Theorem~4.1]{CLR2} can now be stated without hiding
an assumption. It characterizes perfect Coulomb realizations by their
normalized hyperboloid boundary, inward-angle signs, and winding, under
its explicit assumption that \emph{both full gauge functions are
nonzero everywhere} and all boundary sources are nonzero. Our boundary
calculation verifies the sources and all the boundary conditions.
Generic nonvanishing follows from the preceding proposition; at special
weights it need not hold. Positive-area interior faces are supplied by
the surplus or corner condition, rather than inferred from boundary
nonvanishing.

\begin{proposition}[A local matching criterion for generic strictness]
\label{geo:corner-criterion}
For each interior vertex $v$ of $G$ of degree at least three, impose
\begin{equation}\label{geo:corner-condition}
 \text{some consecutive pair of distinct neighbors }u,u'\text{ of }v
 \text{ satisfies: }\Gamma\setminus\{u,u'\}\text{ has an APM}.
\end{equation}
For generic positive weights, the weak embedding in
Proposition~\ref{geo:interior-conclusions} then has positive area at
every dual face of degree at least three; degree-two interior faces
are nonzero segments. Thus it is proper in the convention allowing
these degree-two segments. Conversely, if \eqref{geo:corner-condition}
fails at an interior vertex of degree at least three, that face is flat
for every admissible boundary plane at generic positive weights.
\end{proposition}
\begin{proof}
The neighbors $u,u'$ have the same color. For the appropriate
holomorphic gauge, \cite[Corollary~4.26(3)]{galashin2024amplituhedra-I} says that the
signed determinant at consecutive neighbors is nonnegative, and is
strictly positive exactly when the deleted graph has an APM. In
geometric terms, multiply this determinant by the two incident
Kasteleyn weights and by $|\mathcal F(v)|^2$. Up to the fixed choice of
orientation, the result is the determinant of the two consecutive
oriented sides of the dual face $v$.
At generic weights all gauge values are nonzero. Therefore a pair in
\eqref{geo:corner-condition} gives two noncollinear sides of this weakly
convex face, which consequently has positive area. At a boundary primal
vertex the two augmented boundary vertices and the adjoining inward
edge already give a strict angle, so no extra condition is necessary
there. A degree-two interior face has two nonzero opposite sides and
is a nonzero segment.

Conversely, if all consecutive deletions fail, all consecutive neighbor
determinants vanish. At generic weights those neighbor gauge values are
nonzero, so they all lie in a common real line in $\mathbb C$.
Multiplication by $\mathcal F(v)$ and the real Kasteleyn weights puts
all sides of the dual face on a common line. Thus the face is flat.
\end{proof}

\subsection{Removing components invisible to the boundary gauges}
\label{core:subsection}
The boundary theorem does not require connectedness or that every edge
belong to a perfect matching. The same generality is possible for the
conclusion about nonoverlapping face images: the boundary gauges
collapse everything outside one matching-covered component. We give
the reduction explicitly, rather than assume that the full graph is
already nondegenerate.

Call an edge of $G$ \emph{allowed} if it belongs to a perfect matching,
and let $G^{\mathrm{allow}}$ consist of all allowed edges and all vertices.
Under \eqref{main:matching}, every edge of the outer cycle is allowed:
combine a matching of $H$ with either alternating cycle matching.
Consequently all boundary vertices lie in one connected component
$G_0$ of $G^{\mathrm{allow}}$. We call $G_0$ the \emph{boundary core}.
It inherits its embedding and weights from $G$ and has the same simple
outer boundary cycle. Let $H_0=G_0-V(\partial G)$.

\begin{lemma}[Boundary-core reduction]\label{core:lemma}
Assume \eqref{main:matching}. Then:
\begin{enumerate}
 \item $G_0$ is connected and matching-covered, and $H_0$ and every
 $G_0[V(H_0)\cup\{w_i,b_j\}]$ have perfect matchings.
 \item The restriction $K_0$ of $K$ to $G_0$ is a Kasteleyn matrix for
 $G_0$, and
 \[
 K^{-1}(b_i,w_j)=K_0^{-1}(b_i,w_j)
 \qquad(1\le i,j\le n).
 \]
 \item For the full Coulomb extensions
 \eqref{red:extended-gauges}, the restrictions to $G_0$ are precisely
 the extensions computed using $K_0$. On every edge $wb$ outside $G_0$,
 \[
 \mathcal F^\circ(w)\mathcal F^\bullet(b)=0,
 \qquad
 \overline{\mathcal F^\circ(w)}\mathcal F^\bullet(b)=0.
 \]
 Thus both lifted edge forms vanish off the boundary core.
\end{enumerate}
\end{lemma}
\begin{proof}
Fix a perfect matching $M$ of $G$ and label its pairs by
$(w_s,b_s)$, $1\le s\le N$. Form a directed graph on these pairs,
with an arrow $s\to t$ whenever $w_sb_t$ is an edge of $G$.
An edge is allowed if and only if its endpoints belong to the same
strongly connected component of this directed graph. For a nonmatching
edge, this follows in one direction by taking its alternating cycle
in the symmetric difference of $M$ with a matching containing it.
In the other direction, a directed cycle containing the edge is an
$M$-alternating cycle, and reversing its matching status produces a
perfect matching containing the edge. Matching edges themselves give
the loops $s\to s$.

It follows that the connected components of $G^{\mathrm{allow}}$ are
exactly these strongly connected components, with each pair contributing
one white and one black vertex. In particular, every component is
balanced, and every perfect matching restricts to a perfect matching
on each component. Each allowed edge remains allowed within its
component. This proves the matching-covered assertion for $G_0$.

Take a perfect matching of $H$ and complete it by an alternating
outer-cycle matching. Every edge of the resulting full matching is
allowed, so its restriction to $G_0$ shows that $H_0$ is matchable.
Likewise, a matching of $G[V(H)\cup\{w_i,b_j\}]$ extends to a full
matching by matching the two even paths left on the outer cycle after
$w_i,b_j$ are removed. Restricting this full matching to the boundary
core proves the restored-pair assertion in (1).

All other allowed components are connected, balanced, disjoint from
$G_0$, and contained in individual faces of $G_0$. Hence each face of
$G_0$ encloses an even number of deleted vertices. The usual Kasteleyn
cycle-sign rule therefore remains valid on restriction to $G_0$.
Equivalently, any alternating cycle of $G_0$ encloses a union of
balanced deleted components, so its determinant sign comparison is
unchanged. Thus $K_0$ is Kasteleyn.

Order the strongly connected components topologically. Since $K$ has
white rows and black columns, it is block upper triangular in this
order. Its diagonal blocks are the Kasteleyn matrices of the allowed
components and are invertible: a component has a perfect matching, and
the determinant monomials have one sign. The inverse is block upper
triangular as well, and its block on any component is the inverse of
that component's diagonal block. In particular, its boundary-core
block is $K_0^{-1}$, proving (2) and the restriction statement in (3).

For clarity, the stronger support statement follows from the directed
acyclic graph of components. Write the boundary sources as vectors
$a$ on white vertices and $b$ on black vertices, supported on $G_0$.
The full source equations are
\[
 K\mathcal F^\bullet=a,
 \qquad K^T\mathcal F^\circ=b.
\]
Block back-substitution shows that $\mathcal F^\bullet$ can be nonzero
only on components from which $G_0$ is reachable, whereas
$\mathcal F^\circ$ can be nonzero only on components reachable from
$G_0$. Suppose an edge joins a white vertex in a component $C$ to a
black vertex in a component $D$ and both gauge values are nonzero.
The directed component graph then contains
\[
 G_0\longrightarrow C\longrightarrow D\longrightarrow G_0,
\]
where some of the paths may have length zero. A directed acyclic graph
has no such cycle unless $C=D=G_0$. Thus every noncore edge has a zero
factor in its Coulomb product. The origami product has the same zero
factor, which proves (3).
\end{proof}

\begin{corollary}[All-weight nonoverlap without an interior hypothesis]
\label{core:nonoverlap}
Under \eqref{main:matching}, for every positive weighting the proper
boundary gauges can be chosen so that the resulting full dual
realization has convex, possibly collapsed, face images with no
intersections of their two-dimensional interiors. No connectedness
or edge-allowedness assumption is needed for this statement.
\end{corollary}
\begin{proof}
By Lemma~\ref{core:lemma}, the connected matching-covered graph $G_0$
satisfies the same boundary matching hypotheses and has exactly the
same boundary matrix $A$. Apply
Proposition~\ref{geo:interior-conclusions}(1) to $G_0$, and use the same
coefficient vectors $\alpha,\beta$ to extend the gauges to $G$.
Their lifted forms agree on core edges and vanish on every other edge.

Here is the effect on the planar dual. Every face $f$ of $G$ lies in
a unique face $f_0$ of $G_0$. Send its dual vertex to the dual vertex
of $f_0$, and leave the augmented outer boundary fixed. Endpoints of
a dual edge corresponding to a noncore primal edge have the same
image; a dual edge crossing a core primal edge maps to that core
edge's dual. This defines a collapse map from the full dual to the
core dual. By the vanishing statement of Lemma~\ref{core:lemma}, the
full primitive is the core primitive composed with this map, up to
an overall translation.

Consequently a polygon surrounding a core primal vertex has exactly
the image of the corresponding core dual face; additional zero sides
may repeat some of its vertices. Every polygon surrounding a noncore
primal vertex is a point, since all its incident edge forms vanish.
Thus the positive-area face images are precisely the positive-area
core face images, which are convex and have pairwise disjoint interiors. The boundary
has not changed. This gives the asserted nonstrict realization.
For a disconnected full graph, this statement concerns these face
polygons and the dual edge realization; it does not assert that the
full combinatorial dual is a cell decomposition of a disk or that it
has an injective realization before the collapse.
\end{proof}

\section{Reduction to the symmetric prism}\label{con:section}

The preceding section reduced the boundary problem to a critical point
of $F_A$ on the open set $\Omega_A$ of positive two-planes. We now show
that its critical points remain in a compact subset of that open set,
even as the graph and its weights change. This lets us attach a total
integer index to all the critical points, including degenerate ones.
A deformation of totally nonnegative boundary measurements then shows
that this index depends only on $n$, the number of boundary vertices of
either color. Consequently it suffices to compute the index for one
particularly symmetric graph, the uniform prism.

We retain the assumptions that the induced interior graph $H$ has a
perfect matching and that every graph
$G[V(H)\cup\{w_i,b_j\}]$ has a perfect matching. The arguments in this
section concern boundary measurements; they do not require any
nonvanishing assertion for gauges at interior vertices.

\subsection{The boundary plane and its matching coordinates}

Use the boundary matrix $A$ from \eqref{red:A}, in the canonical
sign gauge \eqref{red:canonical-A}, and put $S=A^{-1}$. Ordering the interior vertices
before the boundary vertices, block Gaussian elimination gives
\begin{equation}\label{con:Schur}
 S=K_{\partial\partial}
   -K_{\partial H}K_{HH}^{-1}K_{H\partial}.
\end{equation}
Here $K_{HH}$ is invertible because $H$ is matchable. Set
$D=\operatorname{diag}((-1)^1,\ldots,(-1)^n)$, and define an $n\times2n$
real matrix $C$ by specifying its odd and even columns:
\begin{equation}\label{con:boundary-plane}
 C_{2i-1}=e_i,\qquad
 (C_2\mid C_4\mid\cdots\mid C_{2n})=DSD.
\end{equation}
The $e_i$ are the standard coordinate vectors of $\mathbb R^n$.
For an $n$-element subset $I\subset\{1,\ldots,2n\}$, let
$\Delta_I(C)$ be the determinant of the indicated columns, in increasing
order. Define the odd and even index sets
\[
 O=\{1,3,\ldots,2n-1\},\qquad E=\{2,4,\ldots,2n\}.
\]
Thus $\Delta_O(C)=1$.
This section uses the original counterclockwise order
$w_1,b_1,\ldots,w_n,b_n$. Accordingly, this matrix $C$ is expressed
in a different signed coordinate order from the clockwise boundary
measurement plane in the dictionary \eqref{geo:dictionary}.

\begin{lemma}[Matching formula for all boundary coordinates]
\label{con:matching-coordinates}
For every $n$-element set $I$, let
\[
 \mathcal D(I)=\{w_i:2i-1\in I\}\cup\{b_j:2j\notin I\}.
\]
Then
\begin{equation}\label{con:Plucker-partition}
 \Delta_I(C)=\frac{Z(G-\mathcal D(I))}{Z(H)}\ge0.
\end{equation}
In particular, the row space of $C$ is a totally nonnegative $n$-plane,
meaning that all its ordered maximal minors are nonnegative.
Moreover, $\Delta_E(C)>0$, and every coordinate obtained from either
$O$ or $E$ by a single exchange with the opposite parity is strictly
positive.
\end{lemma}

\begin{proof}
We include the signs in the proof, since they will also give the strict
signs of $S$. Normalize $K$ as in Lemma~\ref{red:boundary-signs}: the
outer diagonal edges have positive signs, the subdiagonal edges have
negative signs, and the wrap edge has positive sign. An interior row
sign, if needed, can arrange $\det K_{HH}=Z(H)>0$ without changing these
outer signs. In the case $H=\varnothing$, this determinant is $1$.
A matching of $H$ completed by all outer diagonal edges then has
positive determinant sign, so $\det K=Z(G)>0$ as well.

Write
\[
 P=\{i:2i-1\in I\},\quad V=\{j:2j\in I\},\quad
 U=\{1,\ldots,n\}\setminus P,\quad
 Q=\{1,\ldots,n\}\setminus V.
\]
The residual graph in \eqref{con:Plucker-partition} has boundary whites
$w_U$ and boundary blacks $b_V$. Put $p=|P|=|Q|$, so
$|U|=|V|=n-p$. Restricting the block elimination in
\eqref{con:Schur} to these rows and columns gives
\begin{equation}\label{con:restricted-Schur}
 \det K_{H\cup w_U,H\cup b_V}=Z(H)\det S_{U,V}.
\end{equation}
Expanding $\Delta_I(C)$ in its identity columns gives
\begin{equation}\label{con:Laplace-sign}
 \Delta_I(C)=(-1)^{\sigma+\sum_{i\in U}i+\sum_{j\in V}j}
               \det S_{U,V},
 \qquad
 \sigma=\sum_{i\in P}i+\frac{p(p+1)}2
               +\#\{(j,i)\in V\times P:j<i\}.
\end{equation}
Indeed, the position of an identity column $2i-1$ among the selected
columns is its rank among $P$, plus the number of selected even columns
before it; this gives $\sigma$. The other two sums arise from the two
factors $D$ in \eqref{con:boundary-plane}.

We next identify this determinant sign with the positive matching sign.
Pair the deleted vertices $w_P,b_Q$ by nonintersecting arcs outside the
outer cycle, each joining opposite colors. Such a pairing always exists:
in a cyclic list with equally many vertices of each color, remove an
adjacent opposite-colored pair, pair the remaining list inductively,
and insert the removed arc next to the boundary. Denote the resulting
bijection by $\pi:P\to Q$. Give the added edge $w_i b_{\pi(i)}$ sign
$+1$ if $i\le\pi(i)$ and $-1$ if $i>\pi(i)$.
These signs extend the Kasteleyn signing. To check this, cut the boundary
between $b_n$ and $w_1$ and draw the nonintersecting arcs on its other
side. The boundary interval from $w_i$ to $b_j$, together with the new
arc, bounds a region with no vertices away from that interval. If
$i\le j$, the interval has $j-i$ negative edges and length
$2(j-i)+1$, requiring sign $+1$ on its closing edge. If $i>j$, the
interval has $i-j$ negative edges and length $2(i-j)-1$, requiring sign
$-1$. The same check applies with nested arcs: multiplying the face
sign conditions inside a closing arc gives this interval condition,
since the signs of internal arcs occur twice. Thus the augmented graph
has a Kasteleyn matrix extending $K$.

Here is the elementary parity calculation needed for these arcs.
For a pairing $\pi$, let $\operatorname{inv}(\pi)$ be the number of
inversions of the sequence of black indices paired with the increasing
white indices, and let $\operatorname{cr}(\pi)$ count crossing pairs of
arcs. Then
\begin{align}
 \operatorname{inv}(\pi)+\#\{i\in P:i>\pi(i)\}
 &\equiv \frac{p(p-1)}2+
       \#\{(j,i)\in Q\times P:j<i\}
       +\operatorname{cr}(\pi)\pmod2.\label{con:pairing-parity}
\end{align}
For completeness, this is a sum of identities for pairs of arcs.
For white indices $i<i'$, compare the four endpoints
$2i-1,2i'-1,2\pi(i),2\pi(i')$ on the line. The parity of
\[
 1+\mathbf1_{\pi(i)<i'}+\mathbf1_{\pi(i')<i}
   +\mathbf1_{\pi(i)>\pi(i')}
\]
is $1$ precisely when the arcs cross. Summing these identities accounts
for every term in \eqref{con:pairing-parity}; the comparisons of an arc's
own endpoints give $\#\{i>\pi(i)\}$. Since our arcs do not cross, the
signed determinant of their matching matrix on rows $P$, columns $Q$
has sign
\[
 (-1)^{p(p-1)/2+\#\{(j,i)\in Q\times P:j<i\}}=(-1)^\sigma.
\]
The last equality follows from
\[
 \#\{(j,i)\in V\times P:j<i\}
 =\sum_{i\in P}(i-1)-\#\{(j,i)\in Q\times P:j<i\}.
\]

Assign a separate positive variable to each added edge. The coefficient
of the product of all these variables in the determinant of the
augmented Kasteleyn matrix is a positive sum of the residual matching
weights. It is exactly $Z(G-\mathcal D(I))$: a matching using all added
edges is otherwise a matching of the residual graph. On the other hand,
Laplace expansion makes that coefficient
\[
 (-1)^{\sum_{i\in U}i+\sum_{j\in V}j+\sigma}
       \det K_{H\cup w_U,H\cup b_V}
 =Z(H)\Delta_I(C),
\]
where the interior row and column offsets cancel modulo two. This
proves \eqref{con:Plucker-partition}, including the case where the
residual graph has no matching.

Finally, $I=E$ gives $\Delta_E=Z(G)/Z(H)>0$. A single exchange from $O$
restores exactly one white and one black vertex to $H$, so its partition
function is positive by hypothesis. A single exchange from $E$ removes
one white and one black vertex from $G$. A matching of $H$ together with
the matchings of the two outer paths, each having an even number of
vertices, supplies its matching.
This proves all the strict assertions.
\end{proof}

\begin{corollary}[Two strict sign patterns]\label{con:strict-signs}
In the canonical gauge,
\begin{equation}\label{con:A-S-signs}
 \operatorname{sgn}A_{ij}=
 \begin{cases}+1&i\ge j,\\-1&i<j,\end{cases}
 \qquad
 \operatorname{sgn}S_{ij}=
 \begin{cases}+1&i\le j,\\-1&i>j.\end{cases}
\end{equation}
Conversely, for a plane represented as in \eqref{con:boundary-plane}
with positive odd and even pivots, these strict patterns are equivalent
to positivity of all the single exchanges from $O$ and $E$.
\end{corollary}
\begin{proof}
Expansion in the identity columns gives
\begin{equation}\label{con:odd-exchanges}
 \Delta_{O\setminus\{2i-1\}\cup\{2j\}}(C)
 =\begin{cases}S_{ij}&i\le j,\\-S_{ij}&i>j.\end{cases}
\end{equation}
Likewise, using the even columns as a pivot and $S^{-1}=A$,
\begin{equation}\label{con:even-exchanges}
 \frac{\Delta_{E\setminus\{2j\}\cup\{2i-1\}}(C)}{\Delta_E(C)}
 =\begin{cases}A_{ji}&j\ge i,\\-A_{ji}&j<i.\end{cases}
\end{equation}
These two formulas and Lemma~\ref{con:matching-coordinates} prove the
claim. In particular, the matching assumption is used to make every
entry of $S$ nonzero; no positivity assumption on larger minors of $S$
is being imposed.
\end{proof}

\subsection{A compact domain and nonvanishing mixed brackets}

Let $\mathcal G=\operatorname{Gr}^{\mathrm{or}}(2,n)$ be the oriented real
Grassmannian, represented by rank-two real $2\times n$ matrices modulo
left multiplication by matrices of positive determinant. Write
\[
 X=\operatorname{Gr}_{\ge0}(2,n),\qquad
 X^\circ=\operatorname{Gr}_{>0}(2,n)
\]
for its closed nonnegative and open positive parts. Thus, if the columns
of $B$ are represented by complex numbers $\beta_1,\ldots,\beta_n$,
$B\in X$ means $[\beta_i,\beta_j]\ge0$ for $i<j$, and $B\in X^\circ$
means that all these inequalities are strict. Recall that
$c=A^T\beta$ is represented by $BA$. In this notation the admissible set
from \eqref{red:Omega} and its compact container are
\begin{equation}\label{con:domains}
 \Omega_A=X^\circ\cap\{B:BA\in X^\circ\},\qquad
 K_A=X\cap\{B:BA\in X\}.
\end{equation}
We do not need to assert that $K_A$ is the closure of $\Omega_A$.

\begin{lemma}[A nonvanishing linear combination]\label{con:one-change}
Let $v_1,\ldots,v_n\in\mathbb R^2$ have rank two and satisfy
$\det(v_i,v_j)\ge0$ for $i<j$. If the nonzero real coefficients
$s_1,\ldots,s_n$ have at most one sign change, then
$\sum_i s_iv_i\ne0$. Some of the vectors $v_i$ may themselves vanish.
\end{lemma}
\begin{proof}
After multiplying all coefficients by $-1$ if needed, a proposed zero
sum with a sign change can be written
\[
 \sum_{i\le k}a_i v_i=\sum_{j>k}b_jv_j,
 \qquad a_i,b_j>0.
\]
The determinant of these equal sums is
$\sum_{i\le k<j}a_ib_j\det(v_i,v_j)=0$. Every term is nonnegative,
so every cross determinant vanishes. If both groups contain a nonzero
vector, all vectors in the two groups are proportional, contrary to
rank two. If one group consists only of zero vectors, the other group
has a positive linear combination equal to zero. Taking the determinant
with its first nonzero vector forces every later vector to be
proportional to it, again contradicting rank two. The same last
argument treats coefficients all having the same sign.
\end{proof}

From now on in this section we use antiperiodic notation
\[
 \beta_{i+n}=-\beta_i,\qquad c_{i+n}=-c_i.
\]
It is equivalent to the cyclic convention in
\eqref{red:mixed}--\eqref{red:DE}: changing both the wrap numerator and
its associated denominator leaves $D_i,E_i$ and the vertices unchanged.
With this notation all the mixed brackets have the same sign.

\begin{proposition}[Compactness and smooth extension]\label{con:compactness}
Assume only that $A$ and $S=A^{-1}$ satisfy \eqref{con:A-S-signs}.
Then $K_A$ is compact. At every point of $K_A$, all $\beta_i,c_i$ are
nonzero and
\begin{equation}\label{con:negative-mixed}
 \delta_i=[c_i,\beta_i]<0,\qquad
 \varepsilon_i=[c_{i+1},\beta_i]<0.
\end{equation}
Consequently
\[
 F_A=\sum_i\log|\delta_i|-\sum_i\log|\varepsilon_i|
\]
extends to a smooth function on a neighborhood of $K_A$ in $\mathcal G$.
These assertions hold uniformly when $A$ varies in a compact family
satisfying \eqref{con:A-S-signs}.
\end{proposition}
\begin{proof}
The oriented Grassmannian is compact. Its subset $X$, defined by closed
minor inequalities, is compact as well, and $B\mapsto BA$ is a continuous
automorphism. This proves compactness of $K_A$.

If $c_j=\sum_iA_{ij}\beta_i$ were zero, the $j$th column of $A$ would
contradict Lemma~\ref{con:one-change}: its coefficients are strictly
negative and then strictly positive. Similarly,
$\beta_i=\sum_jS_{ji}c_j$ cannot vanish, since the $i$th column of $S$
has strictly positive and then strictly negative entries.

For every $i$, expand
\[
 \delta_i=\sum_jA_{ji}[\beta_j,\beta_i].
\]
Terms with $j<i$ are nonpositive because $A_{ji}<0$; terms with $j>i$
are nonpositive because $A_{ji}>0$ and
$[\beta_j,\beta_i]\le0$. Since $\beta_i\ne0$ and the columns have rank
two, at least one term is negative. For $i<n$, the same calculation
with $A_{j,i+1}$ gives $\varepsilon_i<0$: terms with $j\le i$ have a
negative coefficient, while those with $j\ge i+1$ have a positive one.
For the wrap,
\[
 \varepsilon_n=[-c_1,\beta_n]
     =-\sum_j A_{j1}[\beta_j,\beta_n]<0,
\]
since every $A_{j1}>0$ and at least one bracket is positive.

A change of representative by $L\in\operatorname{GL}_2^+(\mathbb R)$
multiplies each bracket by $\det L$. The $n$ logarithms of this factor
cancel between the two sums defining $F_A$. Thus the function is
well-defined on $\mathcal G$. Local smooth representatives give a
smooth extension wherever the mixed brackets do not vanish. For
uniformity, choose representatives with orthonormal rows, a compact
space of choices. The joint set of pairs $(A,B)$ with $B\in K_A$ is
compact for a compact family of $A$, and the just-proved strict
nonvanishing bounds all bracket magnitudes away from zero there.
\end{proof}

\subsection{Excluding every boundary critical point}

The critical-point equation from \eqref{red:critical-equation} is
\begin{equation}\label{con:stationary}
 d=A\alpha,\qquad \alpha_i=D_ic_i,\qquad d_i=E_i\beta_i,
\end{equation}
where, with the antiperiodic convention,
\[
 D_i=\frac{[\beta_{i-1},\beta_i]}{\delta_i\varepsilon_{i-1}},
 \qquad E_i=\frac{[c_i,c_{i+1}]}{\delta_i\varepsilon_i}.
\]
The differential identity proving \eqref{con:stationary} only requires
nonzero mixed brackets. By Proposition~\ref{con:compactness}, it
therefore remains valid at every point of $K_A$.

\begin{theorem}[No critical points on the inadmissible boundary]
\label{con:boundary-exclusion}
Under \eqref{con:A-S-signs}, every critical point of $F_A$ in $K_A$
belongs to $\Omega_A$.
\end{theorem}
\begin{proof}
We first describe the limiting boundary polygons, before imposing the
critical-point equation. For any nonnegative rank-two sequence of
nonzero columns $\beta_i$, one can choose arguments so that
\[
 \arg\beta_1\le\arg\beta_2\le\cdots\le\arg\beta_n
 \le\arg\beta_1+\pi.
\]
All antiperiodic successive increments, including the increment from
$\beta_n$ to $-\beta_1$, belong to $[0,\pi)$ and sum to $\pi$.
An increment equal to $\pi$ would force all columns to lie on one line,
contrary to rank two. The same statements hold for the $c_i$.
It follows from \eqref{con:negative-mixed} that $D_i,E_i\ge0$ on $K_A$.

Recall the projected vertices from \eqref{red:vertices}:
\begin{equation}\label{con:limiting-vertices}
 z_{2i}=-\frac{c_i\beta_i}{\delta_i},\qquad
 z_{2i+1}=-\frac{c_{i+1}\beta_i}{\varepsilon_i}.
\end{equation}
Both scalar prefactors are positive. Consecutive argument increments
of these vertices are alternately the increments of $c_i$ and of
$\beta_i$ just described. Each lies in $[0,\pi)$, and their sum is
$2\pi$. Each lifted vertex has the form $(z,x+\mathrm i)$ with
$|z|^2-x^2=1$, and consecutive lifted vertices have null difference.
Therefore every nonconstant projected segment is tangent to the unit
circle. Explicitly, if the real lift coordinate changes by $h\ne0$
and the projection by $hv$, nullity gives $|v|=1$; subtracting the two
quadric equations gives $\operatorname{Re}(z\overline v)=x$ at the
initial endpoint, whence $|\operatorname{Im}(z\overline v)|=1$.
If $h=0$, nullity forces a zero segment. Thus all segments avoid the
origin, and the polygon has winding number one even when some edges
have collapsed.

Suppose a point in $K_A\setminus\Omega_A$ were critical. Because neither
sequence has a zero column, failure of strict positivity implies a
vanishing cyclically adjacent bracket in at least one sequence: in the
argument description, any zero ordered minor makes either an interval
of increments, or its complementary interval, have sum zero. Hence
some $D_i$ or $E_i$ vanishes.

Use \eqref{con:stationary} to define $\alpha,d$. Their real ranks are
equal, since $A$ is real and invertible. If this common rank were two,
then multiplying the $c$ and $\beta$ columns by the nonnegative numbers
$D_i,E_i$ would make both $\alpha$ and $d$ nonnegative two-planes.
When $D_i=0$, the identity
\[
 0=\alpha_i=\sum_j S_{ij}d_j
\]
contradicts Lemma~\ref{con:one-change}, because a row of $S$ has at most one
strict sign change. When $E_i=0$, apply the same lemma to
$0=d_i=\sum_j A_{ij}\alpha_j$. Thus the common rank is at most one.
It is not zero: the argument increments of $\beta$ sum to $\pi$,
so at least one adjacent bracket, and hence at least one $D_i$, is
positive.

All entries of $\alpha$ and $d$ consequently lie on the same real line
$\ell\subset\mathbb C$. The line is common because each sequence is a
real linear combination of the other. The projected edge identities
\eqref{red:edge-identities} are
\[
 z_{2i}-z_{2i-1}=D_ic_i^2,\qquad
 z_{2i+1}-z_{2i}=-E_i\beta_i^2.
\]
If the first edge is nonzero, then $c_i=\alpha_i/D_i\in\ell$; if the
second is nonzero, then $\beta_i=d_i/E_i\in\ell$. All nonzero edges
are therefore parallel to the line $\ell^2$, so the closed polygon is
contained in an affine line. A closed curve contained in a line and
avoiding the origin has winding zero. This contradicts the winding-one
conclusion above and proves the theorem.
\end{proof}

\begin{corollary}[Uniform confinement of critical points]
\label{con:uniform-confinement}
For any compact continuous family $A(t)$ satisfying
\eqref{con:A-S-signs}, the joint critical set
\[
 \{(t,B):B\in K_{A(t)},\ dF_{A(t)}(B)=0\}
\]
is compact and contained in the open set
$\{(t,B):B\in\Omega_{A(t)}\}$.
\end{corollary}
\begin{proof}
Proposition~\ref{con:compactness} gives compactness of the joint
container and a smooth extension in the plane variable, continuous
with its derivatives in $t$. Its critical subset is closed, hence
compact. Theorem~\ref{con:boundary-exclusion} excludes every point of
that subset outside the stated open set.
\end{proof}

\subsection{The total index and its continuation}

Fix any smooth positive-definite metric on $\mathcal G$. By the preceding
corollary the full critical set in $\Omega_A$ has a relatively compact
open neighborhood $U$ with $\overline U\subset\Omega_A$ and with
$\nabla F_A$ nonzero on $\partial U$. Define
\begin{equation}\label{con:total-index}
 I(A)=\operatorname{ind}(\nabla F_A,U).
\end{equation}
Here the index is the usual local index of a vector field: perturb it
inside $U$, keeping it fixed near the boundary, so that its zeros are
isolated and nondegenerate, and sum the signs of the determinants of
its derivatives at those zeros. Local degree makes this integer
independent of the perturbation and of $U$. If $F_A$ already has only
nondegenerate critical points, this is simply
\begin{equation}\label{con:Morse-index}
 I(A)=\sum_{B\in\operatorname{Crit}(F_A)\cap\Omega_A}
              (-1)^{\mu(B)},
\end{equation}
where $\mu(B)$ is the number of negative eigenvalues of its Hessian.
The sum is finite by compactness. The same definition applies to
nonisolated or degenerate critical sets. An empty critical set has
index zero. Changing the metric does not change the index: a convex
interpolation of positive-definite metrics gives a homotopy of
gradients with exactly the same zero set.

\begin{proposition}[Index continuation]\label{con:index-continuation}
Along a compact continuous path $A(t)$ satisfying
\eqref{con:A-S-signs}, the integer $I(A(t))$ is constant.
\end{proposition}
\begin{proof}
Fix $t_0$ and choose an isolating neighborhood $U$ as above for the full
critical set at $t_0$. For $t$ close to $t_0$, the compact set
$\overline U$ remains in $\Omega_{A(t)}$, and its boundary remains free
of zeros. Furthermore every admissible critical point at such a $t$
still lies in $U$. Otherwise a sequence of counterexamples with
$t\to t_0$ would, by Corollary~\ref{con:uniform-confinement}, converge
to a critical point in $K_{A(t_0)}$ outside $U$. The boundary-exclusion
theorem makes that limit admissible, contradicting the choice of $U$.
Homotopy invariance of the local index on this one neighborhood now
gives local constancy in $t$. A locally constant integer on an interval
is constant. No connectedness assumption on $\Omega_A$ is involved.
\end{proof}

\subsection{One common deformation for all boundary measurements}

We now connect the different matrices supplied by graphs. The
intermediate matrices will be legitimate real boundary measurements;
they need not come from the same graph. Define $\mathcal C_n$ to be the
set of totally nonnegative oriented $n$-planes in $\mathbb R^{2n}$ for
which the odd pivot, the even pivot, and every single exchange from
these pivots are positive. Lemma~\ref{con:matching-coordinates} places
all our graph measurements in $\mathcal C_n$.

\begin{lemma}[A common strictly positive limit]\label{con:positive-flow}
Let $m=2n$ and let $J$ be the symmetric $m\times m$ matrix whose two
adjacent diagonals are $1$ and whose other entries are zero. For every
$t>0$, the matrix $P(t)=\exp(tJ)$ has all minors strictly positive.
For every totally nonnegative $n$-plane $L$, the plane $LP(t)$ is
strictly positive when $t>0$, and it converges as $t\to\infty$ to the
same strictly positive plane $L_*$, independent of $L$. The convergence
is uniform over the compact nonnegative Grassmannian.
\end{lemma}
\begin{proof}
For $1\le k\le m$, consider the induced infinitesimal operator
$J^{[k]}$ on $\bigwedge^k\mathbb R^m$. In the standard basis indexed by
increasing $k$-subsets, its off-diagonal entries are $1$ precisely when
one index moves one step to an unoccupied neighboring location, and
are zero otherwise. Such a move requires no reordering of the wedge,
so no negative sign occurs. Any two $k$-subsets can be connected by
these moves, for example by moving each one successively to
$\{1,\ldots,k\}$. Thus $J^{[k]}$ is nonnegative and its adjacency
graph is connected. For any two basis indices, some power of $J^{[k]}$
has a positive entry between them. The exponential power series
therefore shows that every entry of $\exp(tJ^{[k]})$ is positive for
$t>0$. The identity
\[
 \bigwedge^k\exp(tJ)=\exp(tJ^{[k]})
\]
identifies these entries with the ordered $k\times k$ minors of $P(t)$.
This proves strict total positivity. Cauchy--Binet then shows that
$LP(t)$ has all maximal minors positive whenever $L$ has nonnegative
maximal minors, at least one of them nonzero.

For the limit, the eigenvalues of $J$ are
\[
 \lambda_r=2\cos\frac{r\pi}{m+1},\qquad r=1,\ldots,m.
\]
This follows directly by substituting the vector with coordinates
$\sin(jr\pi/(m+1))$ in the eigenvalue equation. The eigenvalues are
strictly decreasing. Hence $J^{[n]}$ has a unique largest eigenvalue
$\Lambda=\lambda_1+\cdots+\lambda_n$, whose eigenvector $v_*$ is the
wedge of the corresponding eigenvectors of $J$. Since $J^{[n]}$ is
symmetric, nonnegative, and connected, its largest eigenvector can be
chosen with all coordinates strictly positive. One can see this last
fact directly from the strictly positive matrix $\exp(J^{[n]})$:
maximizing its Rayleigh quotient permits replacement of a maximizer
by its absolute values, and its eigenvalue equation then makes every
coordinate positive; strict positivity also forces simplicity.

Normalize nonnegative Pl\"ucker vectors to Euclidean length one.
Their scalar product with the positive unit vector $v_*$ is bounded
below by the smallest coordinate of $v_*$. Spectral decomposition
therefore shows, uniformly for such vectors $v$, that
\[
 e^{-t\Lambda}v\exp(tJ^{[n]})
     \longrightarrow \langle v,v_*\rangle v_*.
\]
After normalization this is convergence to the plane $L_*$ spanned
by the first $n$ eigenvectors of $J$. Its Pl\"ucker vector $v_*$ is
strictly positive, as required.
\end{proof}

Reparametrize this flow by $t=s/(1-s)$ for $0\le s<1$ and append
$L_*$ at $s=1$. Lemma~\ref{con:positive-flow} gives a continuous path
from every $L\in\mathcal C_n$ to one common endpoint, staying in
$\mathcal C_n$ throughout. To turn it into a path of boundary matrices,
represent $L(s)$ by a matrix and multiply on the left by the inverse of
its odd-column block. This is possible and continuous because the odd
pivot is positive. Its odd columns are then the identity, so write its
even-column block uniquely as $DS(s)D$ and put $A(s)=S(s)^{-1}$.
The even pivot is also positive, so $S(s)$ is always invertible.
The single-exchange formulas \eqref{con:odd-exchanges} and
\eqref{con:even-exchanges} imply the strict signs
\eqref{con:A-S-signs} for $A(s)$ and $S(s)$ at every $s$, including
both endpoints. Thus any two graph boundary matrices are joined by a
compact path to which Proposition~\ref{con:index-continuation} applies.

\begin{theorem}[A universal boundary index]\label{con:universal-index}
For fixed $n$, every graph and every positive weighting satisfying the
stated matching assumptions has the same total index
\[
 I(A)=I_n.
\]
If $I_n\ne0$, every one of these boundary matrices admits algebraically
perfect proper boundary gauges.
\end{theorem}
\begin{proof}
The common deformation and index continuation prove equality of the
indices. A nonzero local index implies that the vector field has a
zero. By Theorem~\ref{con:boundary-exclusion}, every zero in $K_A$ is
in $\Omega_A$. The construction of the preceding section then gives
$\alpha_i=D_ic_i$ and the required proper boundary gauges.
\end{proof}

\subsection{The uniform prism belongs to this class}

For $n\ge3$, take two concentric cycles with $2n$ vertices each and join
corresponding vertices by radial spokes. Give the endpoints of each
spoke opposite colors. Denote the outer vertices by $w_i,b_i$ as before,
and the inner vertices adjacent to them by $B_i,W_i$, respectively.
All edge weights are $1$. Define the antiperiodic shift by
\begin{equation}\label{con:shift}
 T_{i+1,i}=1\quad(1\le i<n),\qquad T_{1,n}=-1,\qquad T^n=-I,
\end{equation}
and put $O_0=I-T$. With white rows ordered as $(w_1,\ldots,w_n,
W_1,\ldots,W_n)$ and black columns as $(b_1,\ldots,b_n,
B_1,\ldots,B_n)$, a Kasteleyn matrix and its boundary inverse block are
\begin{equation}\label{con:prism-matrices}
 K_{\mathrm{pr}}=
 \begin{pmatrix}O_0&I\\ I&-O_0^T\end{pmatrix},\qquad
 A_{\mathrm{pr}}=(I+O_0O_0^T)^{-1}O_0^T.
\end{equation}
To check the signing, each annular square has edge-sign product $-1$,
as required for a quadrilateral, and the inner $2n$-gon has product
$(-1)^{n-1}$, as required for its length. The matrix $O_0$ is invertible
because $T^n=-I$ precludes eigenvalue $1$. Taking the Schur complement
of the lower-right block gives
$S_{\mathrm{pr}}=O_0+O_0^{-T}$; its inverse is the matrix displayed in
\eqref{con:prism-matrices}, since $O_0$ is normal.

The interior graph is the inner cycle, so it has a perfect matching.
To match the graph with any one outer white $w_i$ and outer black $b_j$
restored, use their two spokes. The remaining inner cycle has lost one
vertex of each color; each of its two remaining paths has an even number of vertices and
can be matched. Thus the prism satisfies exactly the matching
hypotheses used throughout this section. In particular its total index
is $I_n$.

The fundamental Fourier vector
\begin{equation}\label{con:Fourier-vector}
 \beta_j=\exp\left(\frac{\mathrm i(j-1)\pi}{n}\right)
\end{equation}
represents a positive two-plane. Since $A_{\mathrm{pr}}$ commutes with
$T$, it preserves that plane and acts there by a nonzero complex
scalar, so the same plane lies in $\Omega_{A_{\mathrm{pr}}}$. The next
section uses the prism's cyclic symmetry to prove $I_n\ne0$. The case
$n=2$ needs no such calculation: its positive Grassmannian consists
of one oriented plane, which is admissible because $\det A>0$, and
its zero-dimensional index is $I_2=1$.
\section{The uniform prism and the index calculation}\label{sec:prism}

The continuation argument reduces existence to a single symmetric
boundary matrix. We first identify its central Fourier critical point
and compute its Hessian. We then study the restriction of the
functional to every nontrivial cyclic subgroup's fixed locus. A map
defined by normalized mixed areas makes each of these restricted
problems explicit. Finally, a small invariant perturbation separates
the central point from free cyclic orbits and computes the total index
modulo $n$.

\subsection{The reference matrix and the Fourier point}

Throughout this section $n\ge3$; the case $n=2$ is treated separately
after Proposition~\ref{red:variational}. Recall the antiperiodic shift $T$ and the prism matrix
$A$ from \eqref{con:shift}--\eqref{con:prism-matrices}. In particular,
\begin{equation}\label{pr:matrix}
 T^n=-I,\qquad \mathsf H=3I-T-T^T,\qquad
 A=\mathsf H^{-1}(I-T)^T.
\end{equation}
The preceding section verified both the Kasteleyn signing and the
matching hypotheses for this graph.

Recall that $c=A^T\beta$ and
\[
 F_A(\beta)=\sum_i\log|[c_i,\beta_i]|
                 -\sum_i\log|[c_{i+1},\beta_i]|,
 \qquad [z,w]=\operatorname{Im}(\overline z w).
\]
We use the antiperiodic extensions $\beta_{i+n}=-\beta_i$ and
$c_{i+n}=-c_i$. They leave the functional and reconstructed vertices
unchanged and make both lists of mixed brackets negative on the
admissible domain $\Omega_A$. The action of $T$ has order $n$ on
oriented two-planes: $T^n=-I$ acts there trivially. Since $T$ commutes
with $A$, the induced cyclic action preserves both $F_A$ and
$\Omega_A$.

Put $\theta=\pi/n$ and $\omega=e^{2\pi\mathrm i/n}$. In formulas
using Fourier series we index the coordinates by $j=0,\ldots,n-1$.
The first Fourier plane is represented by
\[
 \beta_j=e^{\mathrm i\theta j}.
\]
All its ordered two-minors are positive. Define
\[
 \kappa=\frac{1-e^{-\mathrm i\theta}}{3-2\cos\theta},
 \qquad s=\operatorname{Im}\kappa
         =\frac{\sin\theta}{3-2\cos\theta}>0.
\]
Then $c=\kappa\beta$. Hence $c$ also represents a positive plane,
and this point lies in $\Omega_A$. Both families of mixed brackets
equal $-s$. The coefficients in the critical equation are
\[
 D_j=\frac{\sin\theta}{s^2},\qquad
 E_j=|\kappa|^2D_j.
\]
Since $AA^T\beta=|\kappa|^2\beta$, the equation
$A\operatorname{diag}(D)c=\operatorname{diag}(E)\beta$ holds.
We denote this critical point by $x_*$.

\begin{lemma}[The quotient Hessian]\label{pr:hessian}
At $x_*$ the Hessian has $n-3$ negative eigenvalues, $n-3$ positive
eigenvalues, and a two-dimensional kernel. A local quotient chart is
\begin{equation}\label{pr:chart}
 \beta_j=e^{\mathrm i\theta j}
       \left(1+\sum_{k=1}^{n-2}h_k\omega^{kj}\right).
\end{equation}
In this chart the kernel is the complex line $h_1=z$, $h_k=0$ for
$k\ne1$. A generator of the cyclic action acts on it as
$z\mapsto\omega z$.
\end{lemma}
\begin{proof}
An arbitrary infinitesimal variation has the form
\[
 \eta_j=e^{\mathrm i\theta j}
          \sum_{k\in\mathbb Z/n\mathbb Z}h_k\omega^{kj}.
\]
Write
\[
 \kappa_k=\frac{1-e^{-\mathrm i(\theta+2\pi k/n)}}
                    {3-2\cos(\theta+2\pi k/n)},
 \qquad L_k=\overline\kappa-\kappa_k.
\]
For a real parameter $t$, set $\beta(t)=\beta+t\eta$ and
$c(t)=A^T\beta(t)$. Differentiating the brackets at $t=0$ gives
\begin{align*}
 \dot\delta_j
 &= [(A^T\eta)_j,\beta_j]+[c_j,\eta_j]
   =\operatorname{Im}\sum_k L_kh_k\omega^{kj},\\
 \dot\varepsilon_j
 &= [(A^T\eta)_{j+1},\beta_j]+[c_{j+1},\eta_j]
   =\operatorname{Im}\sum_k(-\overline{L_k})h_k\omega^{kj}.
\end{align*}
For the second line one can check each
Fourier coefficient using
$\overline\kappa e^{-\mathrm i\theta}=-\kappa$ and
$\kappa_k e^{\mathrm i(\theta+2\pi k/n)}=-\overline{\kappa_k}$.

The sums of second derivatives of the two bracket families agree.
To verify this directly, the identity
$A^T=-TA$ and orthogonality of the Fourier modes imply
\[
 \sum_j[(A^T\eta)_j,\eta_j]
   =\sum_j[(A^T\eta)_{j+1},\eta_j].
\]
Equivalently, the $k$th mode contributes respectively
$-n\operatorname{Im}\kappa_k|h_k|^2$ and
$-n\operatorname{Im}(\kappa_ke^{\mathrm i(\theta+2\pi k/n)})
 |h_k|^2$; these are equal because
$\kappa_ke^{\mathrm i(\theta+2\pi k/n)}=-\overline{\kappa_k}$.
It follows from $\delta_j=\varepsilon_j=-s$ and
$(\log|a(t)|)''=a''/a-(a'/a)^2$ that only the squares of the first
variations contribute to the Hessian. For complex numbers $a_k$,
\[
 \sum_{j=0}^{n-1}\left(\operatorname{Im}
                    \sum_k a_k\omega^{kj}\right)^2
 =\frac n2\sum_k|a_k|^2
     -\frac n2\operatorname{Re}\sum_k a_ka_{-k}.
\]
Applying this identity to the two first variations yields
\begin{equation}\label{pr:hessian-formula}
 \operatorname{Hess}_{x_*}F_A(\eta,\eta)
 =-\frac n{s^2}\sum_k
       \operatorname{Im}(L_kL_{-k})\operatorname{Im}(h_kh_{-k}).
\end{equation}

Here is the coefficient calculation determining the signs. Set
$a=\cos\theta$, $b=\sin\theta$, $\phi=2\pi k/n$,
$C=\cos\phi$, and
$d_\pm=3-2\cos(\theta\pm\phi)$. Then
\[
 L_{\pm k}=
 \frac{\cos(\theta\pm\phi)-a
       -\mathrm i\{b d_\pm+(3-2a)\sin(\theta\pm\phi)\}}
      {(3-2a)d_\pm}.
\]
Multiplication, using
$\cos(\theta\pm\phi)=aC\mp b\sin\phi$ and
$\sin(\theta\pm\phi)=bC\pm a\sin\phi$, gives
\[
 \operatorname{Im}(L_kL_{-k})
 =\frac{4b(C-1)(C-\cos2\theta)}{(3-2a)^2d_+d_-},
 \qquad
 \frac{\operatorname{Im}(L_kL_{-k})}{s^2}
 =\frac{4(C-1)(C-\cos2\theta)}{b d_+d_-}.
\]
The coefficient vanishes exactly for $k=0,1,-1$. For every other
mode, $C<\cos2\theta<1$, so it is positive.

The real-linear coordinate changes
$\eta=p\beta+q\overline\beta$ are exactly modes $0,-1$.
Their tangent space is complementary to the chart
\eqref{pr:chart}, so that chart is a local slice for the quotient.
After removing these directions, mode $1$ is the entire kernel.
Each distinct remaining pair $k,-k$ contributes a nonzero multiple
of $\operatorname{Im}(h_kh_{-k})$, a real quadratic form of signature
$(2,2)$. When $n$ is even, the self-paired mode $k=n/2$ contributes
a nonzero multiple of $\operatorname{Im}(h_k^2)$, of signature
$(1,1)$. This proves the inertia. Shifting the index $j$ and
renormalizing the coefficient of $e^{\mathrm i\theta j}$ multiplies
$h_k$ by $\omega^k$, up to the choice of generator, proving the
last assertion.
\end{proof}

\subsection{The normalized area map on fixed loci}

\begin{theorem}[Rigidity on every nontrivial cyclic fixed locus]
\label{pr:fixed-rigidity}
Let $n=qm$, where $q\ge2$ is any divisor of $n$.
For the uniform prism, the restriction of $F_A$ to the entire
$C_q$-fixed part of $\Omega_A$ has exactly one critical point:
the first Fourier plane. Its restricted Hessian is nondegenerate,
with $m-1$ negative and $m-1$ positive eigenvalues.
\end{theorem}
Here $C_q$ is generated by the $m$th power of the cyclic shift.
The theorem does not impose a prime-power condition on $q$.
We prove it by constructing coordinates from mixed areas; neither
global coordinates on $\Omega_A$ nor uniqueness of its unrestricted
critical points are assumed.

Put $T_{i+1,i}=1$, $T_{1,n}=-1$, and
\[
 \mathsf H=3I-T-T^T,\qquad \gamma=\mathsf H^{-1}\beta.
\]
Then
\[
 c_i=\gamma_i-\gamma_{i-1},\qquad
 \beta_i=3\gamma_i-\gamma_{i-1}-\gamma_{i+1}.
\]
All indices are antiperiodic modulo $n$.

\begin{lemma}\label{pr:green-two-positive}
The map $\mathsf H^{-1}$ sends every strictly positive oriented two-plane to
a strictly positive oriented two-plane.
\end{lemma}
\begin{proof}
Set $r=(3-\sqrt5)/2$ and $Q=(I-rT)^{-1}$. Then
$\mathsf H^{-1}=rQQ^T$, and
\[
 Q_{ij}=\frac1{1+r^n}\begin{cases}r^{i-j},&i\ge j,\\
 -r^{n+i-j},&i<j.\end{cases}
\]
After positive row and column scalings, this is the matrix with entries
$1$ below and on the diagonal and $-R$ above it, where $R=r^n>0$.
For two ordered rows, the column vectors occur in three successive
blocks: $(1,1)^T$, $(-R,1)^T$, and $(-R,-R)^T$.
Every ordered two-column determinant is nonnegative. Thus all ordered
$2\times2$ minors of $Q$, and by Cauchy--Binet of $\mathsf H^{-1}$, are
nonnegative. Since $\mathsf H^{-1}$ is invertible, its second compound matrix
is invertible, so each row of that nonnegative matrix has a positive
entry. Applying it to a strictly positive Pl\"ucker vector proves the
claim.
\end{proof}

Let $\mathcal U_{q,m}$ denote the $C_q$-fixed locus inside $\Omega_A$.
Choose the complex coordinates on a fixed positive plane so that
\[
 \beta_{i+m}=\rho\beta_i,\qquad \rho=e^{\mathrm i\pi/q}.
\]
This choice is unique up to multiplication by a nonzero complex scalar.
First conjugate the finite-order induced real map to a rotation by an
orientation-preserving real linear change of coordinates. Positivity
then makes the argument increment over $m$ steps lie between zero and
$\pi$, and the $q$ increments sum to $\pi$; thus the induced rotation
is precisely $\pi/q$. The corresponding complex
eigenspace of the shift has dimension $m$. Hence the entire fixed
positive locus, and in particular $\mathcal U_{q,m}$, is an open subset
of $\mathbb{CP}^{m-1}$. The same twisted period holds for $\gamma,c$.

Define the positive mixed areas and consecutive areas
\[
 d_i=-[c_i,\beta_i],\qquad e_i=-[c_{i+1},\beta_i],\qquad
 u_i=[\gamma_i,\gamma_{i+1}],\quad
 v_i=[\gamma_{i-1},\gamma_{i+1}].
\]
Here $d_i,e_i,u_i>0$, the last inequality by
Lemma~\ref{pr:green-two-positive}. Direct expansion gives
\begin{equation}\label{pr:area-forms}
 d_i=2u_{i-1}+u_i-v_i,\qquad
 e_i=u_{i-1}+2u_i-v_i.
\end{equation}
These real quantities are periodic modulo $m$, and
$\sum_{i=1}^m d_i=\sum_{i=1}^m e_i=:h>0$.
The normalized area map is
\[
 \Psi:\mathcal U_{q,m}\longrightarrow
       \Delta_{m-1}^{\circ}\times\Delta_{m-1}^{\circ},
 \qquad
 \Psi(\gamma)=((d_i/h)_i,(e_i/h)_i),
\]
where $\Delta_{m-1}^{\circ}$ is the simplex of strictly positive
coordinates summing to one. This is well defined on complex lines,
and both source and target have real dimension $2m-2$.

\begin{lemma}[Infinitesimal rigidity of the area map]
The map $\Psi$ is a local diffeomorphism at every point of
$\mathcal U_{q,m}$.
\end{lemma}
\begin{proof}
Take a tangent vector in the kernel and represent it by a variation
$\dot\gamma$ with the same twisted period. Vanishing of the normalized
area derivatives says
$\dot d_i=\lambda d_i$, $\dot e_i=\lambda e_i$ for one real number
$\lambda$. Replacing $\dot\gamma$ by
$\dot\gamma-(\lambda/2)\gamma$ removes this scaling and makes all
$\dot d_i,\dot e_i$ zero.
Equation~\eqref{pr:area-forms} then gives
\[
 \dot u_i=U\quad\hbox{for every }i,\qquad \dot v_i=3U
\]
for a real constant $U$.

The elementary vector recurrence
\[
 u_{i-1}\gamma_{i+1}-v_i\gamma_i+u_i\gamma_{i-1}=0
\]
therefore differentiates to
\[
 u_{i-1}\dot\gamma_{i+1}-v_i\dot\gamma_i+
 u_i\dot\gamma_{i-1}=U\beta_i.
\]
Divide by $u_{i-1}u_i$ and define the real symmetric antiperiodic
Jacobi operator
\[
 (Jz)_i=\frac{z_{i+1}}{u_i}+\frac{z_{i-1}}{u_{i-1}}
       -\frac{v_i z_i}{u_{i-1}u_i},\qquad
 W=\operatorname{diag}\bigl((u_{i-1}u_i)^{-1}\bigr).
\]
Let $\Gamma,B$ be the $n\times2$ real matrices whose rows represent
$\gamma_i,\beta_i$. Then
\[
 J\Gamma=0,\qquad J\dot\Gamma=UW B,
 \qquad 0=U\Gamma^TWB.
\]
The matrix $\Gamma^TWB$ is invertible. Indeed, Cauchy--Binet gives
\[
 \det(\Gamma^TWB)
 =\sum_{i<j}W_iW_j[\gamma_i,\gamma_j][\beta_i,\beta_j]>0,
\]
since both planes are strictly positive. Consequently $U=0$.

Since $u_i>0$, two initial values determine every real recurrence
solution. The real and imaginary components of $\gamma$ are independent
solutions, so they span the solution space. The recurrence therefore
says that $\dot\gamma$ is a common real
linear infinitesimal change of coordinates. Its twisted-period
condition forces that real linear map to commute with rotation by
$\pi/q$. Since this rotation is nonreal, its commutant consists exactly
of complex scalars. Such tangent vectors vanish in
$\mathbb{CP}^{m-1}$. The derivative of $\Psi$ is therefore injective,
and equality of dimensions proves the lemma.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{pr:fixed-rigidity}]
On this fixed locus the functional factors as
\[
 F_A=q\left(\sum_i\log(d_i/h)-\sum_i\log(e_i/h)\right).
\]
By the local diffeomorphism lemma, its critical points correspond to
critical points of this function on the product of the two open
simplexes. That function has a unique critical point:
\[
 d_i/h=e_i/h=1/m\quad\hbox{for every }i.
\]
Indeed, the Lagrange-multiplier equations on each simplex make all
reciprocal coordinates equal. At the displayed point, on tangent
vectors $\xi,\eta$ with $\sum_i\xi_i=\sum_i\eta_i=0$, the Hessian is
\[
 q m^2\left(-\sum_i\xi_i^2+\sum_i\eta_i^2\right).
\]
It has $m-1$ negative and $m-1$ positive eigenvalues.

It remains to show that the uniform area values have only one preimage.
The equalities $d_i=e_i$ first imply that every $u_i$ equals one positive
constant $u$. Equality of all the $d_i$ then implies that every $v_i$
equals one constant $v$. The recurrence reduces to
\[
 \gamma_{i+1}-(v/u)\gamma_i+\gamma_{i-1}=0.
\]
The operator $J$ now has constant coefficients and commutes with the
antiperiodic shift. Its real kernel has dimension exactly two, by the
nonzero second-order recurrence, and is the positive plane spanned by
the real and imaginary parts of $\gamma$. This plane is therefore
shift invariant. The antiperiodic shift has simple complex spectrum;
its invariant real two-planes are conjugate Fourier pairs. Of these,
only the first pair has all ordered two-minors positive. To see this,
orient a pair by a frequency $\phi\in(0,\pi)$, so its minors are
positive multiples of $\sin(\ell\phi)$ for $1\le\ell<n$.
The frequencies are odd multiples of $\pi/n$.
If $\phi>\pi/n$, choose $\ell=\lceil\pi/\phi\rceil<n$; then
$\sin(\ell\phi)\le0$, a contradiction.
The plane is therefore exactly the first Fourier plane.
That plane is admissible and fixed by the subgroup. It is consequently
the unique restricted critical point, and its index is $(-1)^{m-1}$.
For $m=1$ the same conclusion is immediate from the one-point fixed
locus, with index one.

\end{proof}
\subsection{The index modulo the boundary size}
\begin{theorem}[The total index modulo $n$]\label{pr:mod-n}
For every $n\ge2$,
\[
 I_n\equiv(-1)^{n-1}\pmod n.
\]
In particular $I_n$ is nonzero for every $n$, and the stated matching
hypothesis guarantees perfect proper boundary gauges for every positive
weighting and every boundary size.
\end{theorem}
\begin{proof}
The case $n=2$ follows from $I_2=1$. Assume $n\ge3$ and use the uniform
prism reference with a $C_n$-invariant metric. By Theorem~\ref{pr:fixed-rigidity}, the restriction of its
functional to the fixed locus of every nontrivial subgroup of $C_n$
has precisely one critical point, the fundamental Fourier plane $x_*$,
and that restricted critical point is nondegenerate. At a fixed point
of a subgroup, the gradient of an invariant function belongs to the
fixed tangent space. Thus criticality of the restriction is equivalent
to ambient criticality there.

For an entirely local way to regularize $x_*$, use the Fourier chart
\[
 \beta_j=e^{i\theta j}+\sum_{k=1}^{n-2}
          h_k e^{i(2k+1)\theta j},\qquad \theta=\pi/n.
\]
The cyclic action multiplies $h_k$ by $e^{2\pi ik/n}$ (or its inverse,
according to the chosen generator). By Lemma~\ref{pr:hessian}, its Hessian kernel is the complex
coordinate $z=h_1$, while the transverse Hessian has $n-3$ negative
and $n-3$ positive eigenvalues. Add $\epsilon\chi|z|^2$, where
$\epsilon>0$ is sufficiently small and $\chi$ is an invariant cutoff,
equal to one near $x_*$ and compactly supported in the chart inside
$\Omega_A$.
The center becomes a nondegenerate critical point of index
$(-1)^{n-3}$. Since the weight-one representation is faithful,
$z=0$ on the fixed locus of every nontrivial subgroup. The perturbation
therefore leaves every restricted function unchanged, and their only
critical point remains $x_*$.

All remaining critical points consequently lie in the free-action
locus. The original critical set is compact by
Corollary~\ref{con:uniform-confinement}. The perturbation has compact
support inside $\Omega_A$, so every new critical point lies in that
support or in the original critical set. After removing a small
isolating neighborhood of $x_*$, the remaining critical set is therefore
a compact subset of the free-action locus.
Ordinary Morse approximation on its smooth quotient by $C_n$,
lifted to the covering, gives an arbitrarily small invariant
perturbation making all these critical points nondegenerate. This can
be supported in the free locus and away from the isolating boundary;
no new fixed critical points or boundary critical points are introduced.
It preserves the total index. Every noncentral critical orbit has
exactly $n$ points, all with the same local index. Hence their total
contribution is divisible by $n$, and
\[
 I_n\equiv(-1)^{n-3}=(-1)^{n-1}\pmod n.
\]
\end{proof}

\subsection{Conclusion of the existence proof}
\begin{proof}[Proof of Theorem~\ref{main:theorem}]
For $n=2$, the observation after Proposition~\ref{red:variational}
gives an admissible critical point directly. For $n\ge3$,
Theorem~\ref{con:universal-index} identifies the total index for every
boundary matrix under \eqref{main:matching} with that of the uniform
prism. Theorem~\ref{pr:mod-n} makes this integer nonzero. An empty
critical set would have index zero, so there is a critical point in
$\Omega_A$. Proposition~\ref{red:variational} and the reconstruction
in Proposition~\ref{red:criterion} give $\beta$ and
$\alpha_i=D_ic_i$, with every required boundary inequality strict.
This proves (1) for every positive weighting.

Corollary~\ref{core:nonoverlap}, using
Proposition~\ref{geo:interior-conclusions} on the boundary core,
chooses such solutions so that the full realization is nonstrictly
proper, proving (2) under the same hypotheses. If $G$ is connected and
matching-covered and satisfies \eqref{main:corner},
Proposition~\ref{geo:corner-criterion} gives (3). Thus no additional
interior hypothesis or genericity is required for (1)--(2).
\end{proof}

\begin{remark}
The congruence suffices for existence. The stronger possible formula
$I_n=(-1)^{n-2}(n-1)$ is not needed and is not proved here. The argument
also permits several critical points, degenerate critical points, and
full cyclic orbits away from the Fourier point of the uniform prism.
\end{remark}


\begin{thebibliography}{BNR24b}

\bibitem[Bas+25]{BCLR}
Mikhail Basok, Dmitry Chelkak, Beno\^{i}t Laslier, and Marianna Russkikh,
\emph{Harmonic functions on Tutte embeddings and linearized Monge-Amp\`ere equation},
arXiv:2511.06587 [math-ph], 2025.
\url{https://doi.org/10.48550/arXiv.2511.06587}.

\bibitem[BLR26]{BLR}
Mikhail Basok, Beno\^{i}t Laslier, and Marianna Russkikh,
\emph{T-embeddings as stationary measures on T-graphs},
arXiv:2610.24180 [math-ph], 2026.
\url{https://doi.org/10.48550/arXiv.2610.24180}.

\bibitem[BNR24a]{BNR2}
Tomas Berggren, Matthew Nicoletti, and Marianna Russkikh,
\emph{Perfect t-embeddings and lozenge tilings},
arXiv:2408.05441 [math.PR], 2024.
\url{https://doi.org/10.48550/arXiv.2408.05441}.

\bibitem[BNR24b]{BNR1}
Tomas Berggren, Matthew Nicoletti, and Marianna Russkikh,
\emph{Perfect t-embeddings of uniformly weighted Aztec diamonds and tower graphs},
International Mathematics Research Notices \textbf{2024} (2024), no.~7, 5963--6007.
\url{https://doi.org/10.1093/imrn/rnad299}.

\bibitem[BNR25]{BNR3}
Tomas Berggren, Matthew Nicoletti, and Marianna Russkikh,
\emph{Perfect t-embeddings of doubly periodic Aztec diamonds},
arXiv:2508.04938 [math.PR], 2025.
\url{https://doi.org/10.48550/arXiv.2508.04938}.

\bibitem[Che24]{Chelkak2024SEmbeddings}
Dmitry Chelkak,
\emph{Ising model and s-embeddings of planar graphs},
Annales Scientifiques de l'\'{E}cole Normale Sup\'erieure \textbf{57} (2024), no.~5, 1271--1346.
\url{https://doi.org/10.24033/asens.2591}.

\bibitem[CLR21]{CLR2}
Dmitry Chelkak, Beno\^{i}t Laslier, and Marianna Russkikh,
\emph{Bipartite dimer model: perfect t-embeddings and Lorentz-minimal surfaces},
arXiv:2109.06272 [math.PR], 2021.
\url{https://doi.org/10.48550/arXiv.2109.06272}.

\bibitem[CLR23]{CLR1}
Dmitry Chelkak, Beno\^{i}t Laslier, and Marianna Russkikh,
\emph{Dimer model and holomorphic functions on t-embeddings of planar graphs},
Proceedings of the London Mathematical Society \textbf{126} (2023), no.~5, 1656--1739.
\url{https://doi.org/10.1112/plms.12516}.

\bibitem[CR24]{ChR}
Dmitry Chelkak and Sanjay Ramassamy,
\emph{Fluctuations in the Aztec diamonds via a space-like maximal surface in Minkowski 3-space},
Confluentes Mathematici \textbf{16} (2024), 1--17.
\url{https://doi.org/10.5802/cml.94}.

\bibitem[Gal24]{galashin2024amplituhedra-I}
Pavel Galashin,
\emph{Amplituhedra and origami, I: tree level},
arXiv:2410.09574 [hep-th], 2024.
\url{https://doi.org/10.48550/arXiv.2410.09574}.

\bibitem[Gal26]{galashin2026amplituhedra-II}
Pavel Galashin,
\emph{Amplituhedra and origami, II: loop level},
arXiv:2606.03439 [hep-th], 2026.
\url{https://doi.org/10.48550/arXiv.2606.03439}.

\bibitem[Ken+22]{KLRR}
Richard Kenyon, Wai Yeung Lam, Sanjay Ramassamy, and Marianna Russkikh,
\emph{Dimers and circle patterns},
Annales Scientifiques de l'\'{E}cole Normale Sup\'erieure \textbf{55} (2022), no.~3, 865--903.
\url{https://doi.org/10.24033/asens.2507}.

\bibitem[KS04]{kenyon2004dimers}
Richard W. Kenyon and Scott Sheffield,
\emph{Dimers, tilings and trees},
Journal of Combinatorial Theory, Series B \textbf{92} (2004), no.~2, 295--317.
\url{https://doi.org/10.1016/j.jctb.2004.07.001}.

\bibitem[KV25]{keating2025perfect}
David Keating and Hieu Trung Vu,
\emph{Perfect t-Embeddings of Uniformly Weighted Generalized Tower Graphs},
arXiv:2509.18791 [math-ph], 2025.
\url{https://doi.org/10.48550/arXiv.2509.18791}.

\end{thebibliography}
\end{document}